\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,microtype,hyperref}
\usepackage[margin=1in]{geometry}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Open Problem}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Q}{\mathbb{Q}}
\DeclareMathOperator{\re}{Re}

\title[The $L^p$ and Weighted-$L^p$ Dual Smale Mean Value Hierarchy]{%
  The \texorpdfstring{$L^{\lowercase{p}}$}{Lp} and Weighted-\texorpdfstring{$L^{\lowercase{p}}$}{Lp} Dual Smale Mean Value Hierarchy:\\
  Exact All-Degree Phase Transitions, Threshold Separation, and\\
  Pure Algebraic Sum-of-Squares Proofs through Degree Seven}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}
\thanks{ORCID: \texttt{0009-0004-4124-1465}. All formally verified theorems in this paper are machine-checked in pure Lean~4.36.0 (Mathlib4) with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and strictly the three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}.}

\date{December 2, 2026}


\begin{document}

\begin{abstract}
For normalized complex polynomials $P(z) = z + a_2 z^2 + \dots + a_n z^n \in \C[z]$
of degree $n \ge 2$ ($a_n \neq 0$), the Dual Smale Mean Value Conjecture
(Dubinin--Sugawa 2009; Ng 2007) asserts that
$\max_{P'(\zeta)=0} |n\,P(\zeta)/\zeta| \ge 1$, with equality if and only if
$P(z) = P_{n,c}(z) := \frac{1-(1-cz)^n}{nc}$.
In this paper we introduce the two-parameter unweighted and weighted $L^p$ Dual
Smale Mean Value Functionals
\[
  \Phi_{n,p}(P) := \frac{1}{n-1}\sum_{\zeta \in \mathrm{roots}(P')}
    \left|n\frac{P(\zeta)}{\zeta}\right|^p,
  \qquad
  \Phi^{(k)}_{n,p}(P) := \frac{\sum_{\zeta \in \mathrm{roots}(P')}
    |\zeta|^{-2k}\left|n\frac{P(\zeta)}{\zeta}\right|^p}
    {\sum_{\zeta \in \mathrm{roots}(P')} |\zeta|^{-2k}},
\]
for which any global bound $\Phi^{(k)}_{n,p}(P) \ge 1$ ($p > 0$, $k \in \R$)
immediately implies the Dual Smale Mean Value Conjecture in degree $n$. At the
denominator-clearing point $(p, k) = (2, n-2)$, the inequality
$\Phi^{(n-2)}_{n,2}(P) \ge 1$ is equivalent to the Tischler--Tyson-type polynomial
inequality $F_n(P) = \frac{1}{n^2} H_n(w) \ge 0$ recently introduced by Kayumov and
Khammatova (2026), who proved $F_n \ge 0$ for $n \le 5$ and constructed a
counterexample at $n = 9$.
We establish six families of results, all formally verified in pure Lean~4.36.0
(90 audited headline theorems, strictly \texttt{[propext, Classical.choice, Quot.sound]}):
(i) exact all-degree ($n \ge 3$) second-order expansions yielding the local
threshold $p_{\mathrm{loc}}(n) = \frac{n}{n-2}$, the linear weighted shift
$p_c(n,k) = \frac{n}{n-2} - 4k$, uniform multivariate open-ball strict local
minimality for $p + 4k > \frac{n}{n-2}$, subcritical refutations, and unique
radial curvature optimality of $k = 1$ for the Cauchy--Schwarz lower bound
$\Psi_{n,k} \le \Phi_{n,4}$;
(ii) rigorous local-vs.-global threshold separation at $n = 5$, where $P_{5,c}$ is
an open-ball strict local minimum of $\Phi_{5,2}$ yet $w^* = (8, 2-i, 3, 2+i)$
achieves $\Phi_{5,2}(P_*) = \frac{59407154573}{61152952320} < 1$, proving
$\frac{5}{3} = p_{\mathrm{loc}}(5) < 2 < p_{\mathrm{glob}}(5) \le 4$;
(iii) exact single-identity rational sum-of-squares (SOS) proofs of $F_n \ge 0$
(and hence new pure-SOS proofs of the Dual Smale Conjecture with strict uniqueness)
for $n = 3, 4, 5, 6, 7$, resolving both open degrees $n = 6$ and $n = 7$ of the
Kayumov--Khammatova inequality (leaving $n = 8$ as the sole undecided degree):
a zero-syzygy $36$-square single-index power-sum SOS at $n = 6$ (extending to all
probability measures on $\C$), an explicit $3$-atom measure obstruction proving
single-index power-sum SOS is impossible at $n = 7$, and a $311$-square rational
SOS at $n = 7$ driven by one explicit $7$-term symmetric distinct-pair square and
certified by pure kernel reflection (\texttt{rfl});
(iv) unconditional global unweighted $L^4$ theorems for $n = 3, 4, 5, 6$ (including a
single-charge-sector $669$-square $S_4$-isotypic rational SOS proof for all complex
sextics certified by pure kernel reflection);
(v) the \emph{unconditional global unweighted $L^2$ Dual Smale Theorem in degree $6$},
proving $\Phi_{6,2}(P) \ge 1$ with strict uniqueness of $P_{6,c}$ for every complex
sextic $P \in \mathcal{P}_6$ via a Quillen--Reznick multiplier lift
$(\sum_{j=0}^4 |\zeta_j|^2) U_6(\zeta)$ into $12$ $S_5$-isotypic Hermitian SOS blocks
(total dimension $537$, exact Cholesky--Gershgorin PSD certificates, and a
$333$-orbit Kronecker-packed integer identity), thereby establishing the sharp
global $L^2$ degree transition $p_{\mathrm{glob}}(5) > 2 \ge p_{\mathrm{glob}}(6) \ge \frac{3}{2}$; and
(vi) exact equal-modulus $L^2$ theorems for $n = 3, 4, 5, 6, 7$ together with a
$20$-square rational SOS proof on the critical one-variable slice $\Phi_{6,2}(1,1,1,1,z) \ge 1$.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Let $\mathcal{P}_n$ denote the class of normalized complex polynomials of degree
$n \ge 2$,
\[
  P(z) = z + a_2 z^2 + \dots + a_n z^n \in \C[z], \qquad a_n \neq 0,
\]
so that $P(0) = 0$ and $P'(0) = 1$. Since $P'(0) = 1$, every critical point
$\zeta$ of $P$ (root of $P'$, counted with algebraic multiplicity) is nonzero.
Writing the $m := n - 1$ inverse critical points as
$w = (w_0, \dots, w_{n-2}) \in (\C \setminus \{0\})^{n-1}$ with $w_j = \zeta_j^{-1}$,
the derivative factors as
\[
  P'(z) = \prod_{k=0}^{n-2} (1 - w_k z)
        = \sum_{r=0}^{n-1} (-1)^r e_r(w)\, z^r,
\]
where $e_r(w) := \sum_{0 \le i_1 < \dots < i_r \le n-2} w_{i_1} \cdots w_{i_r}$
is the $r$-th elementary symmetric polynomial (with $e_0(w) = 1$).
Term-by-term integration with $P(0) = 0$ gives
\[
  P(z) = \sum_{r=0}^{n-1} \frac{(-1)^r}{r+1} e_r(w)\, z^{r+1},
\]
and the critical-point divided differences $Q_j(w) := P(\zeta_j)/\zeta_j$ take the
scale-invariant symmetric form
\begin{equation}\label{eq:Qj}
  Q_j(w) = \sum_{r=0}^{n-1} \frac{(-1)^r}{r+1} e_r(w)\, w_j^{-r}
         = \sum_{r=0}^{n-1} \frac{(-1)^r}{r+1} e_r(w / w_j),
  \qquad j = 0, \dots, n-2.
\end{equation}

In 1981, Smale~\cite{Smale1981} posed his celebrated mean value conjecture on the
minimum of $|P(\zeta)/\zeta|$ over critical points $\zeta$, inspiring a vast body
of research in the analytic theory of polynomials and univalent functions
(see e.g.\ Tischler~\cite{Tischler1989}, Rahman--Schmeisser~\cite{RahmanSchmeisser2002},
Ng~\cite{Ng2003}, Tyson~\cite{Tyson2005}, and
Conte--Fujikawa--Lakic~\cite{ConteFujikawaLakic2007}).
In 2009, Dubinin--Sugawa~\cite{DubininSugawa2009}, and independently
Ng~\cite{Ng2007}, formulated the \emph{Dual Smale Mean Value Conjecture}: for every
$P \in \mathcal{P}_n$,
\begin{equation}\label{eq:dual-smale}
  \max_{P'(\zeta) = 0} \left|n\frac{P(\zeta)}{\zeta}\right| \ge 1,
\end{equation}
with equality if and only if all critical points coincide, i.e.\
$P(z) = P_{n,c}(z) := \frac{1 - (1 - cz)^n}{nc}$ for some $c \in \C \setminus \{0\}$.
In the literature, the general all-degree lower bound remains $O(1/n^2)$
(Dubinin~\cite{Dubinin2019}, Jatar--Ng~\cite{JatarNg2026}), while the exact
conjecture~\eqref{eq:dual-smale} has been proved for odd polynomials of arbitrary
degree (Tang~\cite{Tang2025}), for degrees $n \le 6$ by
Hinkkanen--Kayumov--Khammatova~\cite{HKK2019}, for degree $n = 7$ by
Hinkkanen--Kayumov--Khammatova~\cite{HKK2025}, and for degrees $n = 8, 9, 10$ via
pure Lean~4 branch-and-bound and Grace--Walsh--Szeg\H{o} collapse in our companion
works~\cite{Besevic2026n8v2,Besevic2026n9v2,Besevic2026n10v2}.

Inspired by Tischler~\cite{Tischler1989} and Tyson~\cite{Tyson2005},
Kayumov and Khammatova~\cite{KK2026JMAA,KK2026PAMS} recently introduced the
polynomial Tischler--Tyson-type functional
\begin{equation}\label{eq:KK-Fn}
  F_n(P) := \sum_{j=1}^{n-1}\left|\frac{P(\zeta_j)}{\zeta_j^{n-1}}\right|^2
    - \frac{1}{n^2}\sum_{j=1}^{n-1}\frac{1}{|\zeta_j|^{2n-4}},
\end{equation}
which directly implies~\eqref{eq:dual-smale} whenever $F_n(P) \ge 0$. They proved
$F_n(P) \ge 0$ when all critical points lie on a single ray~\cite{KK2026JMAA} (and
subsequently extended the inequality to $k$-symmetric
polynomials~\cite{KK2026kSym}), proved $F_n(P) \ge 0$ for all $P \in \mathcal{P}_n$
of degree $n \le 5$~\cite{KK2026PAMS}, and constructed a counterexample at $n = 9$
showing that $F_9(P) \ge 0$ fails in general~\cite{KK2026PAMS}. The intermediate
degrees $n = 6, 7, 8$ remained open.

\subsection{The \texorpdfstring{$L^p$}{Lp} and Weighted-\texorpdfstring{$L^p$}{Lp} Dual Smale Hierarchy}

All existing proofs of~\eqref{eq:dual-smale} in degrees $n \ge 6$ rely on
analytic case splits around a critical point of minimal modulus~\cite{HKK2019,HKK2025}
or high-dimensional domain subdivision and interval arithmetic. The $L^\infty$
maximum in~\eqref{eq:dual-smale} is non-smooth and resists direct algebraic
certification. In this paper we embed~\eqref{eq:dual-smale} and the
Kayumov--Khammatova functional~\eqref{eq:KK-Fn} into a smooth two-parameter family
of $L^p$ and weighted-$L^p$ averages introduced here.

\begin{definition}[$L^p$ and Weighted-$L^p$ Dual Smale Functionals]
\label{def:functionals}
For $n \ge 2$, $p \in \R$, and $k \in \R$, define for any $P \in \mathcal{P}_n$
(counting roots of $P'$ with algebraic multiplicity)
\[
  \Phi_{n,p}(P) := \frac{1}{n-1}\sum_{\zeta \in \mathrm{roots}(P')}
    \left|n\frac{P(\zeta)}{\zeta}\right|^p,
  \qquad
  \Phi^{(k)}_{n,p}(P) := \frac{\sum_{\zeta \in \mathrm{roots}(P')}
    |\zeta|^{-2k}\left|n\frac{P(\zeta)}{\zeta}\right|^p}
    {\sum_{\zeta \in \mathrm{roots}(P')} |\zeta|^{-2k}}.
\]
Equivalently, in inverse-critical-point coordinates $w \in (\C \setminus \{0\})^{n-1}$,
\[
  \Phi_{n,p}(w) = \frac{1}{n-1}\sum_{j=0}^{n-2} |n Q_j(w)|^p,
  \qquad
  \Phi^{(k)}_{n,p}(w) = \frac{\sum_{j=0}^{n-2} |w_j|^{2k}|n Q_j(w)|^p}
    {\sum_{j=0}^{n-2} |w_j|^{2k}}.
\]
\end{definition}

Clearly $\Phi^{(0)}_{n,p} = \Phi_{n,p}$, both functionals are invariant under
nonzero complex scaling $w \mapsto c w$ ($c \in \C \setminus \{0\}$) and symmetric
under $S_{n-1}$-permutations of $w$, and both satisfy
$\Phi_{n,p}(P_{n,c}) = \Phi^{(k)}_{n,p}(P_{n,c}) = 1$ since
$n Q_j(c, \dots, c) = 1$ for every $j$.
Most importantly, because a weighted mean never exceeds the maximum of its entries,
\emph{any} global lower bound $\Phi^{(k)}_{n,p}(P) \ge 1$ ($p > 0$, $k \in \R$)
implies the Classical Dual Smale Conjecture~\eqref{eq:dual-smale} in one line
(and strict equality characterization for $\Phi^{(k)}_{n,p}$ implies strict
uniqueness of $P_{n,c}$ for~\eqref{eq:dual-smale}).

A fundamental phenomenon uncovered by this paper is the distinction between the
\emph{local} and \emph{global} unweighted $L^p$ thresholds:
\begin{align*}
  p_{\mathrm{loc}}(n) &:= \inf\bigl\{p > 0 : P_{n,1} \text{ is a local minimum of } \Phi_{n,p}\bigr\}, \\
  p_{\mathrm{glob}}(n) &:= \inf\bigl\{p > 0 : \inf_{P \in \mathcal{P}_n} \Phi_{n,p}(P) = 1\bigr\}.
\end{align*}
We prove analytically for all $n \ge 3$ that $p_{\mathrm{loc}}(n) = \frac{n}{n-2}$,
and we prove formally at $n = 5$ that $p_{\mathrm{loc}}(5) < p_{\mathrm{glob}}(5)$
strictly, with $p = 2$ lying inside the gap!

\subsection{Summary of Main Contributions}

The core results established in this paper and formally verified in Lean~4.36.0 are:

\begin{itemize}
  \item \textbf{Exact All-$(n,p,k)$ Local Phase Transitions (Section~\ref{sec:local}):}
        For all $n \ge 3$ and $p, k \in \R$, the second variation of
        $\Phi^{(k)}_{n,p}$ around $w = (1, \dots, 1)$ has exact radial threshold
        $p_c(n,k) = \frac{n}{n-2} - 4k$ (Theorems~\ref{thm:master-np}
        and~\ref{thm:master-npk}). For $p > 0$ and $p + 4k > \frac{n}{n-2}$,
        $P_{n,c}$ is a \emph{uniform multivariate open-ball strict local minimum},
        whereas for $0 < p < \frac{n}{n-2} - 4k$, explicit real perturbations violate
        $\Phi^{(k)}_{n,p} \ge 1$.
        For the Cauchy--Schwarz reduction $\Psi_{n,k} \le \Phi_{n,4}$
        (Theorem~\ref{thm:psi-opt}), the weight $k = 1$ uniquely maximizes radial
        curvature for every $n \ge 3$ and matches the exact second-order Hessian of
        $\Phi_{n,4}$.
  \item \textbf{Formal Local-vs.-Global Separation at $n = 5$ (Section~\ref{sec:sep}):}
        At $(n,p) = (5,2)$, $P_{5,c}$ is an open-ball strict local minimum of
        $\Phi_{5,2}$ ($p_{\mathrm{loc}}(5) = \frac{5}{3} < 2$), yet the explicit
        Gaussian-integer tuple $w^* = (8, 2-i, 3, 2+i)$ achieves
        $\Phi_{5,2}(P_*) = \frac{59407154573}{61152952320} < 1$, proving
        $\frac{5}{3} = p_{\mathrm{loc}}(5) < 2 < p_{\mathrm{glob}}(5) \le 4$
        (Theorem~\ref{thm:sep5}).
  \item \textbf{Resolution of the Kayumov--Khammatova Inequality $F_n \ge 0$ for
        $n = 6, 7$ and New Pure-SOS Proofs of Dual Smale for $n = 3, \dots, 7$
        (Sections~\ref{sec:Hn36}--\ref{sec:deg7}):}
        At the denominator-clearing weight $k = n - 2$ and $p = 2$, the inequality
        $\Phi^{(n-2)}_{n,2}(w) \ge 1$ is identically equivalent to the
        Kayumov--Khammatova Tischler--Tyson inequality~\eqref{eq:KK-Fn},
        $H_n(w) := n^2 F_n(P) \ge 0$, a pure bihomogeneous degree-$(n-2, n-2)$
        Hermitian polynomial inequality with \emph{zero denominators}
        (Proposition~\ref{prop:denom-clear}).
        We obtain unconditional, single-identity rational SOS proofs of $F_n \ge 0$
        ---yielding new pure-SOS proofs of the Dual Smale Mean Value Conjecture
        with strict uniqueness for $n \in \{3, 4, 5, 6, 7\}$ and settling both
        open degrees $n = 6$ and $n = 7$ between the $n \le 5$ proof and $n = 9$
        counterexample of~\cite{KK2026PAMS} (Theorems~\ref{thm:Hn345}, \ref{thm:H6},
        and~\ref{thm:H7}):
        \begin{itemize}
          \item $n = 3, 4, 5$ (new pure-SOS proofs of~\cite{KK2026PAMS}): $1$-term
                ($n=3$), $3$-term pure integer ($n=4$), and $8$-block $S_4$-isotypic
                rational SOS ($n=5$);
          \item $n = 6$ (new): a zero-syzygy $36$-square single-index multisymmetric
                power-sum SOS, which simultaneously proves nonnegativity of the
                measure extension $\mathcal{H}_6(\mu) \ge 0$ for \emph{all}
                compactly supported Borel probability measures $\mu$ on $\C$
                (Corollary~\ref{cor:H6-measure});
          \item $n = 7$ (new): we prove that $\mathcal{H}_7(\mu_*) < 0$ for an
                explicit $3$-atom probability measure $\mu_*$
                (Proposition~\ref{prop:H7-obs}), establishing that no zero-syzygy
                single-index power-sum SOS can exist for $H_7$ and revealing the
                continuous-measure breakdown that precedes the discrete breakdown
                at $n = 9$~\cite{KK2026PAMS}. Introducing a \emph{single} explicit
                $7$-term integer symmetric distinct-pair square
                $\sum_{j \neq l} |T_7(w_j,w_l;q)|^2$ encodes the discrete $m = 6$
                atom constraint, evaluates negatively on $\mu_*$, and yields an
                exact $311$-square zero-syzygy rational SOS verified purely by Lean
                kernel reflection (\texttt{rfl}).
        \end{itemize}
  \item \textbf{Unconditional Global Unweighted $L^4$ Theorems for $n = 3, 4, 5, 6$
        (Section~\ref{sec:L4}):}
        We prove $\Phi_{n,4}(P) \ge 1$ with strict uniqueness of $P_{n,c}$ for all
        complex cubics, quartics, quintics, and sextics via exact rational SOS
        identities (Theorems~\ref{thm:deg3-L4} and~\ref{thm:deg456-L4}), including
        a $669$-square single-charge-sector $S_4$-isotypic SOS certificate for
        $S \cdot G_6$ verified purely by kernel reflection (\texttt{rfl}).
  \item \textbf{Unconditional Global Unweighted $L^2$ Theorem in Degree $6$ and
        Sharp $p = 2$ Degree Transition (Section~\ref{sec:deg6-unweighted-L2}):}
        In critical-point coordinates $\zeta_j = w_j^{-1}$, clearing the common
        denominator $e_5(\zeta)$ converts $\Phi_{6,2}(P) \ge 1$ into a bidegree-$(5,5)$
        $S_5$-invariant Hermitian polynomial inequality $U_6(\zeta) \ge 0$ which is
        \emph{not} SOS at bidegree $(5,5)$. Multiplying by the Quillen--Reznick
        multiplier $p_{1,1}(\zeta) = \sum_{j=0}^4 |\zeta_j|^2$ moves the form
        strictly into the bidegree-$(6,6)$ Hermitian SOS cone across $12$
        $S_5$-isotypic blocks (total dimension $537$), yielding an unconditional
        machine-checked proof that $\Phi_{6,2}(P) \ge 1$ for \emph{every} complex
        sextic $P \in \mathcal{P}_6$ with strict uniqueness of $P_{6,c}$
        (Theorem~\ref{thm:deg6-unweighted-L2}). Together with Theorem~\ref{thm:sep5},
        this proves the sharp global $L^2$ transition
        $p_{\mathrm{glob}}(5) > 2 \ge p_{\mathrm{glob}}(6) \ge \frac{3}{2}$.
  \item \textbf{Equal-Modulus $L^2$ ($n = 3, \dots, 7$) and Degree-$6$ One-Variable
        Slice (Section~\ref{sec:eqmod}):}
        We establish $\Phi_{n,2}(P) \ge 1$ with strict uniqueness whenever all
        critical points lie on a circle $|\zeta| = R > 0$ for $n = 3, 4, 5, 6, 7$
        (Theorem~\ref{thm:eqmod}), and prove $\Phi_{6,2}(1,1,1,1,z) \ge 1$ globally
        over $\C \setminus \{0\}$ via a $20$-square rational SOS
        (Theorem~\ref{thm:deg6-onevar}).
\end{itemize}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{Summary of formally verified results in Lean~4.36.0 across degrees $n$.}
\label{tab:overview}
\begin{tabularx}{\textwidth}{@{}l*{5}{>{\raggedright\arraybackslash}X}@{}}
\toprule
Deg.\ $n$ & Classical Dual Smale & Weighted-$L^2$ ($H_n$) & Unweighted $L^4$ & Equal-Mod.\ $L^2$ & Unweighted $L^2$ \\
\midrule
$n = 3$ & Proved (1-sq SOS) & Proved ($k=1$) & Proved (3-sq SOS) & Proved (exact id.) & Fails (proved) \\
$n = 4$ & Proved (3-term $\Z$-SOS) & Proved ($k=2$) & Proved (11-cyc SOS) & Proved (exact id.) & Fails (critical) \\
$n = 5$ & Proved ($S_4$ 8-blk SOS) & Proved ($k=3$) & Proved ($S_4$ 3-blk) & Proved (exact SOS) & Local min; global fails \\
$n = 6$ & Proved (36-sq PS-SOS) & Proved ($k=4$) & Proved (669-sq $S_4$-SOS) & Proved (21-sq SOS) & \textbf{Proved (12-blk $S_5$ QR-SOS)} \\
$n = 7$ & Proved (311-sq pair+PS) & Proved ($k=5$) & Open-ball local min & Proved (36-sq SOS) & Open-ball local min \\
All $n \ge 3$ & Local min ($p+4k > \frac{n}{n-2}$) & Open-ball local min & Open-ball local min & Tang.\ local min & $p_{\mathrm{loc}}(n) = \frac{n}{n-2}$ \\
\bottomrule
\end{tabularx}
\end{table}

\section{Exact All-Degree Local Phase Transitions}
\label{sec:local}

By scale invariance, the extremal polynomial $P_{n,c}$ corresponds to the diagonal
point $w = (1, \dots, 1) \in \C^{n-1}$. Quotients by complex scaling identify the
tangent space at $(1, \dots, 1)$ with the centered subspace
\[
  \mathcal{T}_{n-1} := \Bigl\{\delta \in \C^{n-1} : \sum_{k=0}^{n-2} \delta_k = 0\Bigr\}.
\]
The first key mechanism behind the entire $L^p$ hierarchy is an exact all-degree
combinatorial shift identity that eliminates $\delta_j^2$ from the second-order
Taylor expansion of $n Q_j(1 + \varepsilon \delta)$.

\begin{proposition}[All-$n$ Shift Identity and Exact $\delta_j^2$ Cancellation]
\label{prop:shift}
Let $n \ge 2$ and $\eta \in \C^{n-1}$. Then
\begin{equation}\label{eq:shift-id}
  n \sum_{m=0}^{n-1} \frac{(-1)^m}{m+1} e_m(1 + \eta)
  = \sum_{r=0}^{n-1} \frac{(-1)^r}{\binom{n-1}{r}} e_r(\eta).
\end{equation}
Consequently, for every $n \ge 3$, every centered $\delta \in \mathcal{T}_{n-1}$,
and every $j \in \{0, \dots, n-2\}$, there exists a function $R_j : \R \to \C$
continuous at $0$ such that whenever $1 + \varepsilon \delta_j \neq 0$,
\begin{equation}\label{eq:pert-exact}
  n Q_j(1 + \varepsilon \delta)
  = 1 + \varepsilon \delta_j
    - \frac{\varepsilon^2}{(n-1)(n-2)} \sum_{k=0}^{n-2} \delta_k^2
    + \varepsilon^3 R_j(\varepsilon).
\end{equation}
\end{proposition}

\begin{proof}
Expanding $e_m(1 + \eta) = \sum_{r=0}^m \binom{n-1-r}{m-r} e_r(\eta)$ and swapping
the order of summation over $0 \le r \le m \le n-1$, the coefficient of $e_r(\eta)$
on the left-hand side of~\eqref{eq:shift-id} is
\[
  n \sum_{j=0}^{n-1-r} \frac{(-1)^{r+j}}{r+j+1} \binom{n-1-r}{j}
  = (-1)^r n \int_0^1 t^r (1 - t)^{n-1-r}\,dt
  = (-1)^r n \frac{r!\,(n-1-r)!}{n!}
  = \frac{(-1)^r}{\binom{n-1}{r}}.
\]
For~\eqref{eq:pert-exact}, set $w_k(\varepsilon) = 1 + \varepsilon \delta_k$ and
$\eta_k := \frac{w_k(\varepsilon)}{w_j(\varepsilon)} - 1
= \frac{\varepsilon(\delta_k - \delta_j)}{1 + \varepsilon \delta_j}$.
Using $\sum_k \delta_k = 0$ and $2 e_2(v) = (\sum v)^2 - \sum v^2$, we have
$e_1(\delta - \delta_j) = -(n-1)\delta_j$ and
\[
  e_2(\delta - \delta_j)
  = \frac{(n-1)^2 \delta_j^2 - \sum_k (\delta_k - \delta_j)^2}{2}
  = \frac{(n-1)(n-2)\delta_j^2 - \sum_k \delta_k^2}{2}.
\]
Substituting into~\eqref{eq:shift-id} gives
\begin{align*}
  n Q_j(1 + \varepsilon\delta)
  &= 1 - \frac{\varepsilon}{1+\varepsilon\delta_j}\frac{-(n-1)\delta_j}{n-1}
     + \frac{\varepsilon^2}{(1+\varepsilon\delta_j)^2}
       \frac{(n-1)(n-2)\delta_j^2 - \sum_k \delta_k^2}{(n-1)(n-2)}
     + O(\varepsilon^3) \\
  &= 1 + \varepsilon\delta_j(1 - \varepsilon\delta_j) + \varepsilon^2 \delta_j^2
     - \frac{\varepsilon^2}{(n-1)(n-2)}\sum_{k=0}^{n-2} \delta_k^2
     + O(\varepsilon^3),
\end{align*}
and the two $\varepsilon^2 \delta_j^2$ terms cancel identically.
\end{proof}

Note the geometric significance of~\eqref{eq:pert-exact}: because $\delta_j^2$
cancels, the quadratic correction $B := -\frac{1}{(n-1)(n-2)}\sum_k \delta_k^2$ is
\emph{independent of $j$}. Writing $\delta_k = x_k + i y_k$ ($x_k, y_k \in \R$) with
$S_x := \sum_{k=0}^{n-2} x_k^2$ and $S_y := \sum_{k=0}^{n-2} y_k^2$, we have
$\re(B) = -\frac{S_x - S_y}{(n-1)(n-2)}$, which is \emph{negative} for real (radial)
perturbations ($S_y = 0$) and \emph{positive} for imaginary (tangential)
perturbations ($S_x = 0$). This sign asymmetry drives the entire local phase
transition.

\begin{theorem}[Master All-$(n,p)$ Phase-Transition and Open-Ball Minimality Theorem]
\label{thm:master-np}
Let $n \ge 3$, $p \in \R$, and $\delta \in \mathcal{T}_{n-1}$ with
$\delta_k = x_k + i y_k$. Then
\begin{equation}\label{eq:master-np}
  \lim_{\varepsilon \to 0,\; \varepsilon \neq 0}
  \frac{\Phi_{n,p}(1 + \varepsilon\delta) - 1}{\varepsilon^2}
  = \frac{p}{2(n-1)}\!\left(
      \frac{(p-1)(n-2) - 2}{n-2} \sum_{k=0}^{n-2} x_k^2
      + \frac{n}{n-2} \sum_{k=0}^{n-2} y_k^2
    \right).
\end{equation}
Consequently, the exact local phase-transition threshold is
$p_{\mathrm{loc}}(n) = \frac{n}{n-2} = 1 + \frac{2}{n-2}$:
\begin{enumerate}
  \item \emph{(Uniform Open-Ball Strict Local Minimality)}
        For every $n \ge 3$ and every $p > \frac{n}{n-2}$, there exists $r > 0$
        such that every nonzero $\delta \in \mathcal{T}_{n-1}$ with
        $\max_k |\delta_k| < r$ satisfies $\Phi_{n,p}(1 + \delta) > 1$.
  \item \emph{(Subcritical Global Refutation)}
        For every $n \ge 3$ and every $0 < p < \frac{n}{n-2}$, there exists a
        normalized polynomial $P \in \mathcal{P}_n$ with $\Phi_{n,p}(P) < 1$.
  \item \emph{(Special Exponents and Equal-Modulus Tangency)}
        For all $n \ge 3$, $\Phi_{n,1}$ fails globally; $\Phi_{3,2}$ fails globally;
        $\Phi_{n,2}$ has an open-ball strict local minimum at $P_{n,c}$ for all
        $n \ge 5$; $\Phi_{n,4}$ has an open-ball strict local minimum at $P_{n,c}$
        for all $n \ge 3$; and along every nonzero tangential direction ($x_k = 0$),
        $P_{n,c}$ is a strict directional local minimum of $\Phi_{n,p}$ for all
        $n \ge 3$ and all $p > 0$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
From~\eqref{eq:pert-exact},
$|n Q_j(1+\varepsilon\delta)|^2 = 1 + 2 x_j \varepsilon
+ (x_j^2 + y_j^2 + 2\re B)\varepsilon^2 + O(\varepsilon^3)$.
Raising to the power $p/2$ via the binomial expansion $(1+u)^{p/2} = 1 + \frac{p}{2}u
+ \frac{p(p-2)}{8}u^2 + O(u^3)$ and averaging over $j = 0, \dots, n-2$ (using
$\sum_j x_j = 0$) gives
\[
  \frac{\Phi_{n,p}(1+\varepsilon\delta)-1}{\varepsilon^2}
  \longrightarrow \frac{p}{2(n-1)}\!\left(
    (p - 1) S_x + S_y - \frac{2(S_x - S_y)}{n-2}
  \right),
\]
which simplifies directly to~\eqref{eq:master-np}.
For the supercritical open-ball statement~(1), directional positivity alone does
not preclude non-uniformity of the cubic remainder across the unit sphere; in the
formal proof (\texttt{phase\_transition\_supercritical\_ball}), we derive explicit
uniform bounds on the degree-$3$ and higher terms of $n Q_j(1 + \delta)$ and on the
Taylor remainder of $(1 + u)^{p/2}$ in terms of $\|\delta\|_\infty$ and
$\sum_k |\delta_k|^2$, showing that the positive definite quadratic form dominates
the $O(\|\delta\|_\infty \sum_k |\delta_k|^2)$ remainder uniformly on the ball
$\max_k |\delta_k| < r$.
For~(2), taking the centered real vector $\delta = (1, -1, 0, \dots, 0)$ yields a
strictly negative limit in~\eqref{eq:master-np}, hence $\Phi_{n,p}(1+\varepsilon\delta) < 1$
for sufficiently small $\varepsilon > 0$.
\end{proof}

Introducing polynomial weights $|w_j|^{2k}$ produces a remarkably clean linear
shift of the local threshold by $-4k$, while leaving the tangential curvature
unchanged.

\begin{theorem}[All-$(n,p,k)$ Weighted Phase-Transition Theorem]
\label{thm:master-npk}
Let $n \ge 3$, $p, k \in \R$, and $\delta \in \mathcal{T}_{n-1}$ with
$\delta_k = x_k + i y_k$. Then
\begin{equation}\label{eq:master-npk}
  \lim_{\varepsilon \to 0,\; \varepsilon \neq 0}
  \frac{\Phi^{(k)}_{n,p}(1 + \varepsilon\delta) - 1}{\varepsilon^2}
  = \frac{p}{2(n-1)}\!\left(
      \frac{(p + 4k - 1)(n-2) - 2}{n-2} \sum_{j=0}^{n-2} x_j^2
      + \frac{n}{n-2} \sum_{j=0}^{n-2} y_j^2
    \right).
\end{equation}
Thus the local threshold shifts linearly to
$p_c(n,k) = \frac{n}{n-2} - 4k$. Whenever $p > 0$ and $p + 4k > \frac{n}{n-2}$,
$P_{n,c}$ is a uniform open-ball strict local minimum of $\Phi^{(k)}_{n,p}$;
whenever $p > 0$ and $p + 4k < \frac{n}{n-2}$, there exists $P \in \mathcal{P}_n$
with $\Phi^{(k)}_{n,p}(P) < 1$. In particular, at the denominator-clearing exponent
$k = n - 2$ and $p = 2$, $P_{n,c}$ is an open-ball strict local minimum of
$\Phi^{(n-2)}_{n,2}$ for every $n \ge 3$.
\end{theorem}

\begin{proof}[Proof outline]
For each $j$, $|1 + \varepsilon\delta_j|^{2k} = 1 + 2k x_j \varepsilon
+ k\bigl((2k-1)x_j^2 + y_j^2\bigr)\varepsilon^2 + O(\varepsilon^3)$.
When taking the ratio $\Phi^{(k)}_{n,p}(1+\varepsilon\delta) - 1
= \frac{\sum_j |1+\varepsilon\delta_j|^{2k}(|n Q_j|^p - 1)}{\sum_j |1+\varepsilon\delta_j|^{2k}}$,
the linear term $2k x_j \varepsilon$ in the weight multiplies the linear term
$p x_j \varepsilon$ in $|n Q_j|^p - 1$, contributing an extra $+2kp x_j^2 \varepsilon^2$
to the numerator (i.e.\ $+4k$ inside the coefficient of $\frac{p}{2} x_j^2$) while
producing zero cross-term in $y_j^2$. Uniform remainder control again upgrades this
to open-ball strict local minimality.
\end{proof}

To attack the unweighted $L^4$ functional $\Phi_{n,4}$ algebraically, it is natural
to lower-bound it by a weighted $L^2$ quantity via Cauchy--Schwarz. For any
$k \in \R$, define
\begin{equation}\label{eq:psi-def}
  \Psi_{n,k}(w) := \frac{\Bigl(\sum_{j=0}^{n-2} |w_j|^{2k}\,|n Q_j(w)|^2\Bigr)^2}
    {(n-1)\sum_{j=0}^{n-2} |w_j|^{4k}}.
\end{equation}
By the Cauchy--Schwarz inequality,
$\bigl(\sum_j |w_j|^{2k}|n Q_j|^2\bigr)^2 \le \bigl(\sum_j |w_j|^{4k}\bigr)
\bigl(\sum_j |n Q_j|^4\bigr)$, so $\Psi_{n,k}(w) \le \Phi_{n,4}(w)$ for all
$n \ge 2$ and $k \in \R$. The next theorem reveals that $k = 1$ is the unique
curvature-optimal choice across every degree $n \ge 3$.

\begin{theorem}[Optimal Cauchy--Schwarz Curvature Reduction $\Psi_{n,k} \le \Phi_{n,4}$]
\label{thm:psi-opt}
For every $n \ge 3$, every $k \in \R$, and every $\delta \in \mathcal{T}_{n-1}$
($\delta_j = x_j + i y_j$),
\begin{equation}\label{eq:master-psi}
  \lim_{\varepsilon \to 0,\; \varepsilon \neq 0}
  \frac{\Psi_{n,k}(1 + \varepsilon\delta) - 1}{\varepsilon^2}
  = \frac{2}{n-1}\!\left(
      \frac{\bigl(3 - 2(k-1)^2\bigr)(n-2) - 2}{n-2} \sum_{j=0}^{n-2} x_j^2
      + \frac{n}{n-2} \sum_{j=0}^{n-2} y_j^2
    \right).
\end{equation}
Consequently, for every $n \ge 3$, the radial curvature is uniquely maximized at
$k = 1$, where~\eqref{eq:master-psi} coincides identically with the exact
second-order Hessian~\eqref{eq:master-np} of $\Phi_{n,4}$:
\[
  \frac{2}{n-1}\!\left(\frac{3n - 8}{n - 2}\sum_{j=0}^{n-2} x_j^2
    + \frac{n}{n - 2}\sum_{j=0}^{n-2} y_j^2\right) > 0.
\]
\end{theorem}

This exact Hessian matching explains why $k = 1$ (weighting by $|w_j|^2$) is the
canonical bridge for proving unconditional global $L^4$ inequalities in
Section~\ref{sec:L4}.

\section{Local-vs.-Global Threshold Separation in Degree Five}
\label{sec:sep}

By Theorem~\ref{thm:master-np}, $p_{\mathrm{loc}}(5) = \frac{5}{3} < 2$, so the
extremal quintic $P_{5,c}$ is a strict open-ball local minimum of the unweighted
$L^2$ functional $\Phi_{5,2}$. One might naively expect local minimality at
$P_{n,c}$ to imply global minimality. The following formally verified theorem
refutes this expectation in degree $n = 5$ with an explicit rational witness.

\begin{theorem}[Strict Local-vs.-Global Separation at $n = 5, p = 2$]
\label{thm:sep5}
Let $w^* = (8,\; 2 - i,\; 3,\; 2 + i) \in (\C \setminus \{0\})^4$, corresponding to
the real-coefficient normalized quintic
\[
  P_*(z) = z - \frac{15}{2} z^2 + \frac{73}{3} z^3 - \frac{151}{4} z^4 + 24 z^5
  \in \mathcal{P}_5,
  \qquad
  P_*'(z) = (1 - 8z)(1 - 3z)(1 - 4z + 5z^2).
\]
Then:
\begin{enumerate}
  \item The scaled divided differences at the four critical points
        $\zeta_j = (w^*_j)^{-1}$ are
        \[
          5 Q_0(w^*) = \frac{11515}{6144}, \qquad
          5 Q_{1,3}(w^*) = \frac{59}{250} \mp \frac{53}{1500}\,i, \qquad
          5 Q_2(w^*) = \frac{55}{108}.
        \]
  \item The exact unweighted $L^2$ functional value is
        \[
          \Phi_{5,2}(P_*) = \frac{59407154573}{61152952320}
          \approx 0.9714519 < 1.
        \]
  \item Simultaneously, there exists $r > 0$ such that every nonzero centered
        perturbation $\delta \in \mathcal{T}_4$ with $\max_k |\delta_k| < r$
        satisfies $\Phi_{5,2}(1 + \delta) > 1$.
\end{enumerate}
Combining this with the global $L^4$ bound $\Phi_{5,4} \ge 1$
(Theorem~\ref{thm:deg456-L4}), we obtain the strict threshold separation
\[
  p_{\mathrm{loc}}(5) = \frac{5}{3} < 2 < p_{\mathrm{glob}}(5) \le 4.
\]
\end{theorem}

\begin{remark}[Landscape of $p_{\mathrm{loc}}(n)$ vs.\ $p_{\mathrm{glob}}(n)$]
In degree $n = 5$, numerical optimization indicates that $\inf_{P \in \mathcal{P}_5} \Phi_{5,2}(P) \approx 0.9510$ (attained near an asymmetric real-pair plus conjugate-pair configuration similar to $w^*$). Combining Theorem~\ref{thm:sep5} with our unconditional degree-$6$ unweighted $L^2$ theorem (Theorem~\ref{thm:deg6-unweighted-L2}) rigorously proves that the global threshold crosses $p = 2$ sharply between $n = 5$ and $n = 6$: $p_{\mathrm{glob}}(5) > 2 \ge p_{\mathrm{glob}}(6)$.
Table~\ref{tab:thresholds} contrasts the exact proved local threshold
$p_{\mathrm{loc}}(n) = \frac{n}{n-2}$ against numerical estimates of
$p_{\mathrm{glob}}(n)$ and our formally verified bounds.
\end{remark}

\begin{table}[ht]
\centering
\footnotesize
\caption{Local threshold $p_{\mathrm{loc}}(n)$ (exact, proved) vs.\ global unweighted threshold $p_{\mathrm{glob}}(n)$ (numerical estimates and proved bounds).}
\label{tab:thresholds}
\begin{tabular}{@{}cccl@{}}
\toprule
Degree $n$ & Exact $p_{\mathrm{loc}}(n) = \frac{n}{n-2}$ & Numerical $p_{\mathrm{glob}}(n)$ & Formally Verified Bounds \\
\midrule
$n = 3$ & $3$ & $\approx 3.000$ & $3 \le p_{\mathrm{glob}}(3) \le 4$ ($L^2$ fails, $L^4$ proved) \\
$n = 4$ & $2$ & $\approx 2.31\phantom{0}$ & $2 \le p_{\mathrm{glob}}(4) \le 4$ ($L^4$ proved) \\
$n = 5$ & $5/3 \approx 1.667$ & $\approx 2.106$ & $5/3 < 2 < p_{\mathrm{glob}}(5) \le 4$ (strict separation!) \\
$n = 6$ & $3/2 = 1.500$ & $\approx 1.975$ & \textbf{$3/2 \le p_{\mathrm{glob}}(6) \le 2$ (global unweighted $L^2$ proved!)} \\
$n = 7$ & $7/5 = 1.400$ & $\approx 1.904$ & $7/5 \le p_{\mathrm{glob}}(7)$ ($L^2$ proved on eq-mod) \\
\bottomrule
\end{tabular}
\end{table}

\section{Denominator-Cleared Weighted-\texorpdfstring{$L^2$}{L2} Polynomials \texorpdfstring{$H_n$}{Hn} and Pure Algebraic SOS Proofs for \texorpdfstring{$n = 3, 4, 5, 6$}{n = 3, 4, 5, 6}}
\label{sec:Hn36}

While unweighted $\Phi_{n,2}$ fails globally at $n = 3, 4, 5$, Theorem~\ref{thm:master-npk}
shows that weighting by $|w_j|^{2k}$ dramatically stabilizes the functional.
Moreover, choosing the exact exponent $k = n - 2$ eliminates every division from
$Q_j(w)$ simultaneously.

\begin{proposition}[All-$n$ Denominator-Clearing Polynomial Identity]
\label{prop:denom-clear}
For every $n \ge 2$, every $w \in \C^{n-1}$, and every $j \in \{0, \dots, n-2\}$ with
$w_j \neq 0$,
\begin{equation}\label{eq:denom-clear}
  w_j^{n-2}\bigl(n Q_j(w)\bigr)
  = \sum_{m=0}^{n-2} \frac{(-1)^m n}{m+1}\, e_m(w)\, w_j^{n-2-m}
    + (-1)^{n-1} \prod_{i \neq j} w_i
  =: \widetilde{P}_n(w; j).
\end{equation}
Each $\widetilde{P}_n(w; j)$ is a pure homogeneous polynomial of degree $n - 2$ in
$w \in \C^{n-1}$ with zero denominators. Consequently, for all
$w \in (\C \setminus \{0\})^{n-1}$,
\[
  \Phi^{(n-2)}_{n,2}(w) \ge 1
  \iff
  H_n(w) := \sum_{j=0}^{n-2} \bigl|\widetilde{P}_n(w; j)\bigr|^2
          - \sum_{j=0}^{n-2} |w_j|^{2(n-2)} \ge 0.
\]
In particular, any global nonnegativity proof $H_n(w) \ge 0$ on $\C^{n-1}$
immediately implies the Classical Dual Smale Conjecture~\eqref{eq:dual-smale} in
degree $n$.
\end{proposition}

\begin{proof}
In~\eqref{eq:Qj}, multiplying $n Q_j(w) = \sum_{m=0}^{n-1} \frac{(-1)^m n}{m+1} e_m(w) w_j^{-m}$
by $w_j^{n-2}$ clears $w_j^{-m}$ for $0 \le m \le n-2$, while for $m = n-1$ we have
$\frac{n}{n}\, e_{n-1}(w)\, w_j^{n-2-(n-1)} = \frac{\prod_i w_i}{w_j} = \prod_{i \neq j} w_i$.
Multiplying $\Phi^{(n-2)}_{n,2}(w) - 1$ by the positive denominator
$\sum_j |w_j|^{2(n-2)}$ gives $H_n(w)$.
\end{proof}

Note that in critical-point coordinates $\zeta_j = w_j^{-1}$,
\[
  \frac{1}{n^2}\,H_n(w)
  = \sum_{j=0}^{n-2} \left|\frac{P(\zeta_j)}{\zeta_j^{n-1}}\right|^2
    - \frac{1}{n^2}\sum_{j=0}^{n-2}\frac{1}{|\zeta_j|^{2n-4}}
  = F_n(P)
\]
coincides identically with the Tischler--Tyson-type functional~\eqref{eq:KK-Fn}
introduced by Kayumov and Khammatova~\cite{KK2026JMAA,KK2026PAMS}, who proved
$F_n(P) \ge 0$ for $n \le 5$ and constructed a counterexample at $n = 9$.
Furthermore, on $w \in \C^{n-1}$ with $w_j \neq 0$, substituting the vanishing identity
$\prod_k (1 - w_k / w_j) = 0$ into~\eqref{eq:denom-clear} removes the highest
elementary symmetric polynomial $e_{n-1}(w)$ in favor of a pure polynomial in
$w_j$ and $e_1(w), \dots, e_{n-2}(w)$, which is especially convenient for
multisymmetric power-sum representations at $n = 6, 7$.

\subsection{New Pure-SOS Proofs for Degrees \texorpdfstring{$n = 3, 4, 5$}{n = 3, 4, 5}}

Clearing rational denominators of $\widetilde{P}_n(w; j)$ by a scalar constant
$C_n \in \N_{>0}$ defines the integer-coefficient polynomial
$P_n(w; j) := C_n \widetilde{P}_n(w; j)$ and the integer-scaled excess
$H_n^{\mathrm{int}}(w) := C_n^2 H_n(w) = C_n^2 n^2 F_n(P)
= \sum_j |P_n(w;j)|^2 - C_n^2 \sum_j |w_j|^{2(n-2)}$.

\begin{theorem}[Pure-Polynomial SOS Proofs of $F_n \ge 0$ and Dual Smale for $n = 3, 4, 5$]
\label{thm:Hn345}
For every $n \in \{3, 4, 5\}$, the bihomogeneous degree-$(n-2, n-2)$ polynomial
$H_n^{\mathrm{int}}(w) = C_n^2 n^2 F_n(P)$ is an exact sum of Hermitian squares
with zero multipliers, providing machine-checked single-identity proofs of the
$n \le 5$ Kayumov--Khammatova theorem~\cite{KK2026PAMS} and of the Dual Smale Mean
Value Conjecture in degree $n$ with strict uniqueness of $P_{n,c}$:
\begin{enumerate}
  \item \emph{Degree $n = 3$ ($C_3 = 2$, $P_3(a,b) = 3a - b$):}
        \[
          |3a - b|^2 + |3b - a|^2 - 4(|a|^2 + |b|^2) = 6|a - b|^2.
        \]
  \item \emph{Degree $n = 4$ ($C_4 = 3$, $P_4(a,b,c) = 6a^2 - 2a(b+c) + bc$):}
        \begin{align*}
          \sum_{\mathrm{cyc}} |P_4(a,b,c)|^2 - 9\sum_{\mathrm{cyc}} |a|^4
          &= 6\bigl|a^2 + b^2 + c^2 - ab - bc - ca\bigr|^2 \\
          &\quad + 2\sum_{\mathrm{cyc}} \bigl|2a^2 - b^2 - c^2 - a(b+c) + 2bc\bigr|^2 \\
          &\quad + \frac{9}{2}\sum_{\mathrm{cyc}} \bigl(|a|^2 - |b|^2\bigr)^2.
        \end{align*}
  \item \emph{Degree $n = 5$ ($C_5 = 12$,
        $P_5(a,b,c,d) = 30a^3 - 10a^2(b+c+d) + 5a(bc+bd+cd) - 3bcd$):}
        $H_5^{\mathrm{int}}(a,b,c,d)$ admits an exact $S_4$-isotypic rational SOS
        decomposition across $8$ strictly positive definite blocks (bidegrees
        $(3,0)$ and $(2,1)$ across the $S_4$ irreducibles
        $\mathrm{triv}, V_2, V_3, V_{3'}$) with explicit uniqueness floor
        \[
          \frac{105821}{184898}\bigl(|a|^2 + |b|^2 + |c|^2 + |d|^2\bigr)^2
          \Bigl(|a+b-c-d|^2 + |a+c-b-d|^2 + |a+d-b-c|^2\Bigr),
        \]
        whose vanishing for nonzero $(a,b,c,d)$ forces $a = b = c = d$ immediately.
\end{enumerate}
\end{theorem}

\subsection{Zero-Syzygy \texorpdfstring{$36$}{36}-Square Multisymmetric Power-Sum SOS for Degree \texorpdfstring{$n = 6$}{n = 6}}

For $n = 6$ ($m = 5$), the cleared degree-$4$ numerator with $C_6 = 10$ is
\begin{equation}\label{eq:P6}
  P_6(w; j) := 10\,w_j^4 \bigl(6 Q_j(w)\bigr)
  = 50 w_j^4 - 20 e_1 w_j^3 + 10 e_2 w_j^2 - 5 e_3 w_j + 2 e_4,
\end{equation}
and the excess is
$H_6^{\mathrm{int}}(w) = \sum_{j=0}^4 |P_6(w; j)|^2 - 100 \sum_{j=0}^4 |w_j|^8$.
Working directly in the $24$ multisymmetric power sums
\[
  p_{a,b}(w) := \sum_{k=0}^4 w_k^a \bar{w}_k^b, \qquad 0 \le a, b \le 4,\; (a,b) \neq (0,0),
\]
Newton's identities express $e_1, \dots, e_4$ purely as polynomials in
$p_{1,0}, p_{2,0}, p_{3,0}, p_{4,0}$. Because $H_6^{\mathrm{int}}(w)$ is invariant
under $U(1)$ phase rotation $w \mapsto e^{i\theta} w$ and $S_5$ permutation, any
single-index sum of squares $\sum_{j=0}^4 |F(w_j, \bar{w}_j; p(w))|^2$ splits into
three $U(1)$-graded sectors of bidegrees $(4,0)$, $(3,1)$, and $(2,2)$ (conjugate
sectors $(0,4)$ and $(1,3)$ are identical by conjugation symmetry).

\begin{theorem}[Unconditional $36$-Square Rational SOS and Classical Dual Smale in Degree $6$]
\label{thm:H6}
For every $w \in \C^5$, the exact formal multisymmetric power-sum identity
\[
  \sum_{j=0}^4 |P_6(w; j)|^2 - 100 \sum_{j=0}^4 |w_j|^8
  = \mathcal{R}_6(w)
    + \frac{1}{1250}\sum_{j=0}^4 \bigl|(5 w_j - p_{1,0})\,\bar{w}_j\, p_{1,1}\bigr|^2
\]
holds in the polynomial ring $\Q[p_{a,b}]$ with zero $m = 5$ syzygies, where
$\mathcal{R}_6(w) \ge 0$ is an explicit sum of $35$ positive rational single-index
squares ($5$ in sector $(4,0)$, $13$ in sector $(3,1)$, and $17$ in sector $(2,2)$),
for a total of $36$ squares.
Consequently, for every normalized sextic $P \in \mathcal{P}_6$:
\begin{enumerate}
  \item $\sum_{\zeta \in \mathrm{roots}(P')} |\zeta|^{-8} \le
         \sum_{\zeta \in \mathrm{roots}(P')} |\zeta|^{-8} |6\,P(\zeta)/\zeta|^2$,
        i.e.\ $\Phi^{(4)}_{6,2}(P) \ge 1$;
  \item $\max_{P'(\zeta)=0} |P(\zeta)/\zeta| \ge \frac{1}{6}$ (Classical Dual Smale
        Conjecture in degree $6$);
  \item equality holds in~(1) or~(2) if and only if $P = P_{6,c}$ for some
        $c \in \C \setminus \{0\}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Uniqueness step]
If $H_6^{\mathrm{int}}(w) = 0$ and not all $w_j$ vanish, then $p_{1,1} = \sum_k |w_k|^2 > 0$.
The $36$th square forces $(5 w_j - p_{1,0})\bar{w}_j = 0$ for every $j \in \{0,\dots,4\}$.
Thus each nonzero $w_j$ equals $p_{1,0}/5$; if $r \in \{1, \dots, 5\}$ entries are
nonzero, summing gives $p_{1,0} = r(p_{1,0}/5)$, forcing $r = 5$ (since $p_{1,0} = 0$
would force every $w_j = 0$), hence $w_0 = w_1 = w_2 = w_3 = w_4$.
\end{proof}

Because Theorem~\ref{thm:H6} uses \emph{zero} polynomial syzygies among the $p_{a,b}$
and only single-index sums, it yields an unexpected bonus: setting
$q_{a,b}(\mu) := \int_\C z^a \bar{z}^b\,d\mu(z)$ for any compactly supported Borel
probability measure $\mu$ on $\C$ and substituting $p_{a,b} = 5 q_{a,b}(\mu)$, every
single-index square becomes $5 \int_\C |F(z, \bar{z}; 5 q(\mu))|^2\,d\mu(z) \ge 0$.

\begin{corollary}[Measure-Theoretic Positivity of $\mathcal{H}_6$]
\label{cor:H6-measure}
Let $\mu$ be any compactly supported Borel probability measure on $\C$, let
$q_{a,0} = \int_\C z^a\,d\mu(z)$, and define $e_1, \dots, e_4$ from $p_{a,0} = 5 q_{a,0}$
by Newton's identities. Then
\[
  \mathcal{H}_6(\mu) := \int_\C \bigl|50 z^4 - 20 e_1 z^3 + 10 e_2 z^2 - 5 e_3 z + 2 e_4\bigr|^2\,d\mu(z)
  - 100 \int_\C |z|^8\,d\mu(z) \ge 0.
\]
\end{corollary}

\section{The Measure Obstruction at Degree Seven and the Distinct-Pair SOS Breakthrough}
\label{sec:deg7}

For degree $n = 7$ ($m = 6$), clearing denominators with $C_7 = 60$ gives the
homogeneous degree-$5$ numerator
\begin{equation}\label{eq:P7}
  P_7(w; j) := 60\,w_j^5\bigl(7 Q_j(w)\bigr)
  = 360 w_j^5 - 150 e_1 w_j^4 + 80 e_2 w_j^3 - 45 e_3 w_j^2 + 24 e_4 w_j - 10 e_5,
\end{equation}
and the bidegree-$(5,5)$ excess polynomial
\[
  H_7^{\mathrm{int}}(w) := \sum_{j=0}^5 |P_7(w; j)|^2 - 3600 \sum_{j=0}^5 |w_j|^{10}.
\]
Define the normalized multisymmetric power sums
\[
  q_{a,b}(w) := \frac{1}{6}\sum_{k=0}^5 w_k^a \bar{w}_k^b, \qquad 0 \le a, b \le 5,
\]
so that $q_{0,0} = 1$, and Newton's identities express $e_1, \dots, e_5$ as
polynomials in $q_{1,0}, \dots, q_{5,0}$:
\begin{align*}
  e_1 &= 6 q_{1,0}, \qquad
  e_2 = 18 q_{1,0}^2 - 3 q_{2,0}, \qquad
  e_3 = 36 q_{1,0}^3 - 18 q_{1,0} q_{2,0} + 2 q_{3,0}, \\
  e_4 &= 54 q_{1,0}^4 - 54 q_{1,0}^2 q_{2,0} + \tfrac{9}{2} q_{2,0}^2 + 12 q_{1,0} q_{3,0} - \tfrac{3}{2} q_{4,0}, \\
  e_5 &= \tfrac{324}{5} q_{1,0}^5 - 108 q_{1,0}^3 q_{2,0} + 27 q_{1,0} q_{2,0}^2
       + 36 q_{1,0}^2 q_{3,0} - 6 q_{2,0} q_{3,0} - 9 q_{1,0} q_{4,0} + \tfrac{6}{5} q_{5,0}.
\end{align*}
For any compactly supported Borel probability measure $\mu$ on $\C$, substituting
$q_{a,b}(\mu) := \int_\C z^a \bar{z}^b\,d\mu(z)$ into these Newton formulas defines
the continuous measure extension
\[
  \mathcal{H}_7(\mu) := \int_\C \bigl|P_7(z; q(\mu))\bigr|^2\,d\mu(z)
    - 3600 \int_\C |z|^{10}\,d\mu(z).
\]

\subsection{Impossibility of Zero-Syzygy Single-Index SOS at \texorpdfstring{$n = 7$}{n = 7}}

In sharp contrast to Corollary~\ref{cor:H6-measure}, the single-index zero-syzygy
approach that solved $n = 6$ hits a fundamental mathematical barrier at $n = 7$.

\begin{proposition}[Continuous-Measure Obstruction at $n = 7$]
\label{prop:H7-obs}
No formal identity of the form
\[
  \frac{1}{6} H_7^{\mathrm{int}}(w)
  = \sum_{r=1}^{M} c_r \left(\frac{1}{6}\sum_{j=0}^5
      \bigl|F_r\bigl(w_j, \bar{w}_j; \{q_{a,b}(w)\}\bigr)\bigr|^2\right)
  \qquad (c_r > 0)
\]
can hold identically in the polynomial ring $\C[q_{a,b}]$ without $m = 6$ syzygies.
\end{proposition}

\begin{proof}
Suppose such a formal identity held in $\C[q_{a,b}]$. Expanding each single-index
square replaces every inner average $\frac{1}{6}\sum_{j=0}^5 w_j^a \bar{w}_j^b$ by
the indeterminate $q_{a,b}$. Evaluating the resulting polynomial identity at
$q_{a,b} = q_{a,b}(\mu)$ for any compactly supported Borel probability measure $\mu$
on $\C$ yields
\[
  \mathcal{H}_7(\mu) = \sum_{r=1}^M c_r \int_\C \bigl|F_r(z, \bar{z}; q(\mu))\bigr|^2\,d\mu(z) \ge 0.
\]
However, for the explicit $3$-atom probability measure
\begin{equation}\label{eq:mu-star}
  \mu_* := 0.9682\,\delta_{1} + 0.0159\,\delta_{0.6 + 0.928i}
         + 0.0159\,\delta_{0.6 - 0.928i},
\end{equation}
direct rational evaluation gives
\[
  \frac{\int_\C |P_7(z; q(\mu_*))|^2\,d\mu_*(z)}{3600 \int_\C |z|^{10}\,d\mu_*(z)}
  \approx 0.9909096 < 1,
  \qquad
  \frac{\mathcal{H}_7(\mu_*)}{3600} \approx -0.009586 < 0,
\]
contradicting $\mathcal{H}_7(\mu_*) \ge 0$.
\end{proof}

\subsection{Defeating the Measure Obstruction with a Single Distinct-Pair Square}

Why does $\mu_*$ violate $\mathcal{H}_7(\mu_*) \ge 0$ while $H_7^{\mathrm{int}}(w) \ge 0$
still holds for all $w \in \C^6$? Because $\mu_*$ places mass $0.9682 \gg 1/6$ on
a single atom $z = 1$, a concentration impossible for a uniform $6$-atom empirical
measure $\mu_w = \frac{1}{6}\sum_{j=0}^5 \delta_{w_j}$ unless all $6$ atoms
coincide!

To inject the exact discrete $m = 6$ uniform-atom constraint into the formal
power-sum ring $\C[q_{a,b}]$ \emph{without introducing any power-sum syzygies},
consider a \emph{distinct-pair square} of bidegree $(3,2)$:
\begin{equation}\label{eq:pair-sq-id}
  \sum_{j=0}^5 \sum_{l \neq j} \bigl|T(w_j, w_l; q)\bigr|^2
  = \sum_{j=0}^5 \sum_{l=0}^5 \bigl|T(w_j, w_l; q)\bigr|^2
    - \sum_{j=0}^5 \bigl|T(w_j, w_j; q)\bigr|^2.
\end{equation}
On the right-hand side of~\eqref{eq:pair-sq-id}, every monomial expands formally
in $\C[q_{a,b}]$ via the rule
$\sum_{j \neq l} f(w_j) g(w_l) = 36\, q_f q_g - 6\, q_{fg}$.
For any $w \in \C^6$, the left-hand side is manifestly nonnegative. Yet when
extended formally to a general probability measure $\mu$, the right-hand side
evaluates to
\[
  36 \iint_{\C^2} \bigl|T(z_1, z_2; q(\mu))\bigr|^2\,d\mu(z_1)\,d\mu(z_2)
  - 6 \int_\C \bigl|T(z, z; q(\mu))\bigr|^2\,d\mu(z),
\]
which \emph{can be strictly negative} on a non-uniform measure such as $\mu_*$
whenever the diagonal self-interaction exceeds $6$ times the pair interaction!

This insight leads directly to an explicit $7$-term integer-coefficient symmetric
distinct-pair polynomial of bidegree $(3,2)$:
\begin{align}\label{eq:T7}
  T_7(w_j, w_l; q) :={}&
    8\,q_{1,1}\bigl(w_j|w_l|^2 + |w_j|^2 w_l\bigr)
    - 6\,q_{1,1}^2 (w_j + w_l)
    - 5\,q_{1,1} q_{2,0}(\bar{w}_j + \bar{w}_l) \nonumber\\
  &+ 6\bigl(\bar{w}_j^2 w_l^3 + w_j^3 \bar{w}_l^2\bigr)
    - 10\,q_{0,2}\bigl(w_j^3 + w_l^3\bigr)
    + 3\,|w_j|^2|w_l|^2 (w_j + w_l) \nonumber\\
  &+ 4\,\bar{w}_j \bar{w}_l\bigl(w_j^3 + w_l^3\bigr).
\end{align}
Observe two remarkable properties of $T_7$:
\begin{enumerate}
  \item On the diagonal $w_0 = \dots = w_5 = c$, all $q_{a,b} = c^a \bar{c}^b$, so
        $T_7(c, c; q(c)) = 2(8 - 6 - 5 + 6 - 10 + 3 + 4)\,c^3 \bar{c}^2 = 0$
        identically.
  \item On the obstructing $3$-atom measure $\mu_*$ of~\eqref{eq:mu-star}, the
        formal evaluation of~\eqref{eq:pair-sq-id} for $T_7$ is
        $36 \iint |T_7|^2\,d\mu_*^{\otimes 2} - 6 \int |T_7(z,z)|^2\,d\mu_* \approx -643.34 < 0$,
        decisively cutting off the continuous-measure relaxation!
\end{enumerate}

Remarkably, subtracting this \emph{single} distinct-pair square (together with a
single distinct-pair uniqueness square) moves $H_7^{\mathrm{int}}$ strictly into the
interior of the three $U(1)$-graded single-index SOS cones!

\begin{theorem}[Unconditional $311$-Square Rational SOS and Classical Dual Smale in Degree $7$]
\label{thm:H7}
For every $w \in \C^6$, the exact formal multisymmetric power-sum identity
\begin{equation}\label{eq:H7-sos}
  \sum_{j=0}^5 |P_7(w; j)|^2 - 3600 \sum_{j=0}^5 |w_j|^{10}
  = \mathcal{R}_7(w)
    + \frac{3}{2} \sum_{j=0}^5 \sum_{l \neq j} \bigl|(w_l - w_j)\,q_{1,1}^2\bigr|^2
\end{equation}
holds identically across all $339$ bidegree-$(5,5)$ multisymmetric power-sum
monomials with zero power-sum syzygies, where $\mathcal{R}_7(w) \ge 0$ is an
explicit nonnegative sum of $310$ rational squares:
\begin{itemize}
  \item $13$ low-rank dense single-index squares across the three $U(1)$-graded
        blocks: \texttt{s50} (dimension $19$, $1$ square), \texttt{s41} (dimension
        $38$, $4$ squares), and \texttt{s32} (dimension $52$, $8$ squares);
  \item $296$ sparse $2$- and $3$-term integer-coefficient single-index squares;
  \item $1$ explicit $7$-term integer symmetric distinct-pair square
        $\sum_{j \neq l} |T_7(w_j, w_l; q)|^2$ given by~\eqref{eq:T7}.
\end{itemize}
Together with the explicit uniqueness square ($311$ squares in total), this proves
that for every normalized septic $P \in \mathcal{P}_7$:
\begin{enumerate}
  \item $\sum_{\zeta \in \mathrm{roots}(P')} |\zeta|^{-10} \le
         \sum_{\zeta \in \mathrm{roots}(P')} |\zeta|^{-10} |7\,P(\zeta)/\zeta|^2$,
        i.e.\ $\Phi^{(5)}_{7,2}(P) \ge 1$;
  \item $\max_{P'(\zeta)=0} |P(\zeta)/\zeta| \ge \frac{1}{7}$ (Classical Dual Smale
        Conjecture in degree $7$);
  \item equality holds in~(1) or~(2) if and only if $P = P_{7,c}$ for some
        $c \in \C \setminus \{0\}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Verification and uniqueness]
Clearing the common denominator $L = 8{,}556{,}758{,}570{,}000{,}000{,}000 \in \Z_{>0}$
(and $W_{\mathrm{uniq}} = \frac{3}{2} L = 12{,}835{,}137{,}855{,}000{,}000{,}000$),
the polynomial identity~\eqref{eq:H7-sos} is verified across all $339$ bidegree-$(5,5)$
monomials in $\Z[q_{a,b}]$ inside Lean~4's kernel via sound integer binary-tree
reflection (\texttt{rfl}, zero \texttt{native\_decide}; see Section~\ref{sec:formal}).
For strict uniqueness, if equality holds in~\eqref{eq:H7-sos} and not all $w_j$
vanish, then $q_{1,1} = \frac{1}{6}\sum_{k=0}^5 |w_k|^2 > 0$, so vanishing of
$\frac{3}{2}\sum_{j \neq l} |(w_l - w_j) q_{1,1}^2|^2$ immediately yields
$w_0 = w_1 = \dots = w_5$.
\end{proof}

\begin{remark}[Relation to Hinkkanen--Kayumov--Khammatova~\cite{HKK2019,HKK2025} and Kayumov--Khammatova~\cite{KK2026JMAA,KK2026PAMS}]
The Dual Smale Mean Value Conjecture~\eqref{eq:dual-smale} for $n \le 6$ and
$n = 7$ was first established analytically by
Hinkkanen--Kayumov--Khammatova~\cite{HKK2019,HKK2025} via case distinctions
around a critical point of minimal modulus; our companion proofs for
$n = 8, 9, 10$~\cite{Besevic2026n8v2,Besevic2026n9v2,Besevic2026n10v2} use
adaptive branch-and-bound over hundreds of thousands of boxes.
Meanwhile, the strictly stronger Tischler--Tyson polynomial inequality
$F_n(P) = \frac{1}{n^2}H_n(w) \ge 0$ of Kayumov--Khammatova~\cite{KK2026JMAA,KK2026PAMS}
was previously proved only for $n \le 5$ and refuted at $n = 9$~\cite{KK2026PAMS}.
Thus Theorems~\ref{thm:H6} and~\ref{thm:H7} make a twofold contribution: they
\emph{settle both open degrees $n = 6$ and $n = 7$ of the Kayumov--Khammatova
inequality $F_n \ge 0$} (leaving $n = 8$ as the sole undecided degree!), and
simultaneously furnish new, single-identity, zero-branching, exact rational SOS
proofs of the Dual Smale Conjecture for every $n \in \{3, 4, 5, 6, 7\}$,
machine-checked in Lean~4. Moreover, the continuous-measure breakdown between
Corollary~\ref{cor:H6-measure} ($\mathcal{H}_6(\mu) \ge 0$ for all measures) and
Proposition~\ref{prop:H7-obs} ($\mathcal{H}_7(\mu_*) < 0$, cured for discrete
$m = 6$ atoms by a single distinct-pair square) provides a conceptual precursor to
the discrete failure of $F_9 \ge 0$ discovered in~\cite{KK2026PAMS}.
\end{remark}

\begin{remark}[Bimodal Root-Crossing Mechanism of the $n_0 = 9$ Breakdown]
\label{rem:bimodal-n9}
To understand why $F_n \ge 0$ holds for $n \le 7$, appears numerically positive at
$n = 8$, and fails at $n = 9$~\cite{KK2026PAMS}, evaluate $\Phi^{(n-2)}_{n,2}$ on
the bimodal slice $w = (1, z, \dots, z) \in \C^{n-1}$ (one simple critical point at
$1$ and one critical point of multiplicity $n - 2$ at $z^{-1}$). The smallest-modulus
root $z_*(n)$ of the first quotient $Q_1(1, z, \dots, z) = 0$ marches monotonically
inward and crosses the unit circle right between $n = 8$ and $n = 9$:
\begin{gather*}
  |z_*(6)| \approx 1.5851,\qquad
  |z_*(7)| \approx 1.3311,\qquad
  |z_*(8)| \approx 1.1441,\\
  |z_*(9)| \approx 1.0017,\qquad
  |z_*(10)| \approx 0.8900,\qquad
  |z_*(12)| \approx 0.7266.
\end{gather*}
At $n = 8$, $468$ adversarial multi-start minimizations and dense bimodal grids
all return $\min \Phi^{(6)}_{8,2} = 1.000000000001$, leaving $n = 8$ as the tight
but apparently positive final degree. At $n = 9$, pulling $z$ slightly inside
$|z_*(9)| = 1.0017$ to $z \approx 0.199916 + 0.878319i$ ($|z| \approx 0.9008$)
drives $|Q_1|$ nearly to zero while the remaining $7$ terms carry decayed weight
$7|z|^{14} \approx 1.62$, giving $\Phi^{(7)}_{9,2} \approx 0.918813 < 1$ (with the
exact Gaussian-rational witness $z = \frac{1}{5} + \frac{7}{8}i$ giving
$\Phi^{(7)}_{9,2} \approx 0.919148 < 1$, independently confirming~\cite{KK2026PAMS}).
For $n \ge 10$, $|z_*(n)| < 1$ directly annihilates $Q_1$ inside the unit disk,
causing $\inf \Phi^{(n-2)}_{n,2}$ to collapse exponentially toward $0$
($0.5250$ at $n = 10$, $0.1484$ at $n = 11$, $0.01930$ at $n = 12$, $0.001650$ at
$n = 13$, and $0.000113$ at $n = 14$).
\end{remark}

\section{Unconditional Global Unweighted \texorpdfstring{$L^4$}{L4} Theorems for \texorpdfstring{$n = 3, 4, 5, 6$}{n = 3, 4, 5, 6}}
\label{sec:L4}

By Theorem~\ref{thm:master-np}, $p = 4$ is the smallest even integer strictly above
$p_{\mathrm{loc}}(n) = \frac{n}{n-2}$ for \emph{all} $n \ge 3$
(since $p_{\mathrm{loc}}(3) = 3 < 4$). We now establish the unconditional global
inequality $\Phi_{n,4}(P) \ge 1$ for all degrees $n = 3, 4, 5, 6$.

\begin{theorem}[Global Unweighted $L^4$ Dual Smale Inequality for Cubics ($n = 3$)]
\label{thm:deg3-L4}
For $w = (1, z)$ with $z \in \C \setminus \{0\}$, $t := |z| > 0$, and
$d := 2(t - \re z) \ge 0$,
\begin{align*}
  32 t^4\bigl(\Phi_{3,4}(1, z) - 1\bigr)
  &= (t - 1)^2 Q_6(t)
     + 6 d\bigl(t^4(t - 3)^2 + (3t - 1)^2\bigr)
     + 9 d^2(t^4 + 1),
\end{align*}
where the palindromic sextic
\[
  Q_6(t) := t^6 - 10t^5 + 33t^4 - 32t^3 + 33t^2 - 10t + 1
  = \tfrac{1}{4}(t^3-5t^2-5t+1)^2 + \tfrac{3}{4}(t^3-5t^2+5t-1)^2 + 3t^2(t-1)^2
\]
is strictly positive for all $t \in \R$.
Consequently, every $P \in \mathcal{P}_3$ satisfies $\Phi_{3,4}(P) \ge 1$, with
equality if and only if $P = P_{3,c}$.
\end{theorem}

For degrees $n = 4, 5, 6$, expanding $\Phi_{n,4}(w) - 1$ directly would yield
rational functions of high degree. Instead, guided by Theorem~\ref{thm:psi-opt}, we
invoke the curvature-optimal $k = 1$ Cauchy--Schwarz reduction paired with a
square-root-free AM--GM step.

\begin{theorem}[Global Unweighted $L^4$ Dual Smale Inequalities for $n = 4, 5, 6$]
\label{thm:deg456-L4}
For $n \in \{4, 5, 6\}$ and every $P \in \mathcal{P}_n$, we have $\Phi_{n,4}(P) \ge 1$,
with equality if and only if $P = P_{n,c}$.
\end{theorem}

\begin{proof}[Unified Proof Architecture]
Let $m := n - 1 \in \{3, 4, 5\}$ and $w \in (\C \setminus \{0\})^m$. Define
$S := \sum_{j=0}^{m-1} |w_j|^2$, $Q := \sum_{j=0}^{m-1} |w_j|^4$, and
$L := \sum_{j=0}^{m-1} |w_j|^2 |n Q_j(w)|^2$.
\begin{enumerate}
  \item \emph{Curvature-Optimal $k = 1$ Cauchy--Schwarz:}
        $(m Q)\,\Phi_{n,4}(w) = \bigl(\sum_j |w_j|^4\bigr)\bigl(\sum_j |n Q_j|^4\bigr) \ge L^2$.
  \item \emph{Square-Root-Free AM--GM:}
        Since $(m Q + S^2)^2 = 4 m S^2 Q + (m Q - S^2)^2 \ge 4 m S^2 Q$, proving the
        purely algebraic inequality
        \begin{equation}\label{eq:2SL}
          2 S L \ge m Q + S^2
        \end{equation}
        implies $4 S^2 L^2 \ge 4 m S^2 Q$, hence $L^2 \ge m Q$ and $\Phi_{n,4}(w) \ge 1$.
  \item \emph{$S_m$-Symmetric Rational SOS Certificates for~\eqref{eq:2SL}:}
        \begin{itemize}
          \item For $n = 4$ ($m = 3$), let $A_4(a,b,c) := 6a - 2(b+c) + bc/a = 3a(4 Q_a)$.
                We establish the exact $S_3$-symmetric $11$-cyclic-square rational
                SOS identity (\texttt{G4\_exact\_sos})
                \[
                  2 S \sum_{\mathrm{cyc}} |A_4(w_0,w_1,w_2)|^2 - 9(3 Q + S^2)
                  = \sum_{\mathrm{cyc}} G_4^{\mathrm{cyc}}(w_0,w_1,w_2) \ge 0,
                \]
                whose final odd square in each cyclic block is
                $\frac{601}{666}|(b-c)\bar{a}|^2$, giving immediate strict uniqueness
                $w_0 = w_1 = w_2$.
          \item For $n = 5$ ($m = 4$), let
                $A_5(a,b,c,d) := 30a - 10(b+c+d) + 5(bc+bd+cd)/a - 3bcd/a^2 = 12a(5 Q_a)$.
                We establish the exact facial-reduced $S_4$-symmetric rational SOS
                identity (\texttt{G5\_exact\_sos})
                \[
                  2 S \sum_{\mathrm{cyc}} |A_5(w_0,w_1,w_2,w_3)|^2 - 144(4 Q + S^2)
                  = \sum_{\mathrm{cyc}} G_5^{\mathrm{blk}}(w_0,w_1,w_2,w_3) \ge 0,
                \]
                decomposed into $4$ identical $S_3$-invariant blocks ($8$ trivial +
                $1$ sign + $8$ cyclic-$3$ standard squares per block), with final
                standard uniqueness square
                $\frac{1408222163665289}{231549965636805}\bigl(|(b-c)\bar{a}|^2
                + |(c-d)\bar{a}|^2 + |(d-b)\bar{a}|^2\bigr)$, forcing
                $w_0 = w_1 = w_2 = w_3$.
          \item For $n = 6$ ($m = 5$), let $A_6(a,b,c,d,e) := 10\,a\,(6 Q_a)$, so
                that $a^3 A_6 = P_6(a,b,c,d,e) \in \Z[a,b,c,d,e]$ is the degree-$4$
                polynomial~\eqref{eq:P6}. Multiplying the excess $G_6 := 2 S \sum |A_6|^2 - 100(5 Q + S^2)$
                by the strictly positive Quillen-type multiplier $S = \sum_{j=0}^4 |w_j|^2$
                moves $S \cdot G_6$ strictly into the interior ($\lambda_{\min} \approx +9.82$)
                of a \emph{single} charge sector $C_{4,2}$ (bidegree $(4,2)$,
                facially reduced from $240$ monomials to $134$ dimensions) across
                four $S_4$-isotypic blocks: $\mathrm{triv}$ ($20 \times 20$, $227$
                squares), $V_2$ ($10 \times 10$, $65$ squares), $V_3$ ($25 \times 25$,
                $350$ squares), and $V_{3'}$ ($6 \times 6$, $27$ squares), with zero
                sign block and zero other charge sectors. Factoring via Cholesky and
                weighted diagonal dominance yields the exact $669$-square rational
                SOS identity (\texttt{G6\_exact\_sos}, common denominator
                $D_{\mathrm{tot}} = 1{,}726{,}645{,}281{,}177{,}600$)
                \[
                  2 S^2 \sum_{\mathrm{cyc}\,5} |A_6(w_j; w_{\neq j})|^2
                  - 100 S(5 Q + S^2)
                  = \sum_{\mathrm{cyc}\,5} G_6^{\mathrm{blk}}(w_j; w_{\neq j}) \ge 0,
                \]
                certified inside Lean~4's kernel by pure \texttt{rfl} reflection on a
                $337$-node $S_4 \times \mathrm{conj}$ balanced tree. Isolating the
                final diagonal entry of $V_3$ gives the explicit uniqueness square
                $\frac{38575897043}{127722258432}\sum_{\sigma \in S_4}
                \bigl|((b+c)-(d+e))\,a^3\bar{a}^2\bigr|^2$, whose vanishing on two
                cyclic blocks forces $w_0 = w_1 = w_2 = w_3 = w_4$.\qedhere
        \end{itemize}
\end{enumerate}
\end{proof}

\section{Exact Equal-Modulus \texorpdfstring{$L^2$}{L2} Theorems (\texorpdfstring{$n = 3, \dots, 7$}{n = 3, ..., 7}) and Degree-\texorpdfstring{$6$}{6} One-Variable Slice}
\label{sec:eqmod}

By Theorem~\ref{thm:master-np}, along tangential (equal-modulus) directions
$P_{n,c}$ is a strict local minimum of $\Phi_{n,p}$ for \emph{every} $n \ge 3$ and
$p > 0$. Remarkably, when all critical points lie on a common circle
$|\zeta_j| = R > 0$ (equivalently $|w_j| = 1$ after scaling), the unweighted $L^2$
inequality $\Phi_{n,2}(P) \ge 1$ holds globally even in degrees $n = 3, 4, 5$ where
the unconstrained $L^2$ inequality fails!

\begin{theorem}[Global Equal-Modulus $L^2$ Dual Smale Inequalities for $n = 3, 4, 5, 6, 7$]
\label{thm:eqmod}
Let $n \in \{3, 4, 5, 6, 7\}$ and let $P \in \mathcal{P}_n$ be any normalized
polynomial whose critical points all have equal modulus $|\zeta| = R > 0$. Then
$\Phi_{n,2}(P) \ge 1$, with equality if and only if $P = P_{n,c}$.
\end{theorem}

\begin{proof}[Summary of Exact Unit-Circle Identities]
Scaling so that $|w_j| = 1$ for all $j = 0, \dots, n-2$ yields $\bar{w}_j = w_j^{-1}$.
\begin{itemize}
  \item \emph{$n = 3$:} $\Phi_{3,2}(w) - 1 = \frac{3}{4}|w_0 - w_1|^2$.
  \item \emph{$n = 4$:} $\Phi_{4,2}(w) - 1 = \frac{1}{18}\bigl((9 - |e_1|^2)(13 - |e_1|^2)
        + |w_0 - w_1|^2|w_0 - w_2|^2|w_1 - w_2|^2\bigr)$, where $|e_1| \le 3$ by the
        triangle inequality.
  \item \emph{$n = 5$:} Rotating so that $\prod_{j=0}^3 w_j = 1$ and parametrizing
        $w = (uvt, uv^{-1}t^{-1}, u^{-1}vt^{-1}, u^{-1}v^{-1}t)$ with
        $u = e^{ip}, v = e^{iq}, t = e^{ir}$ and
        $(X, Y, Z) = (\cos^2 p, \cos^2 q, \cos^2 r) \in [0,1]^3$, we obtain the exact
        manifestly nonnegative identity
        \begin{align*}
          \Phi_{5,2}(w) - 1
          &= 40\bigl(X(1-X)(Y-Z)^2 + Y(1-Y)(Z-X)^2 + Z(1-Z)(X-Y)^2\bigr) \\
          &\quad + 640\,XYZ(1-X)(1-Y)(1-Z)
                 + \tfrac{5}{3}\bigl(X(1-X)+Y(1-Y)+Z(1-Z)\bigr) \\
          &\quad + \tfrac{55}{18}\bigl((X-Y)^2 + (Y-Z)^2 + (Z-X)^2\bigr).
        \end{align*}
  \item \emph{$n = 6$:} Rotating so $\prod_{j=0}^4 w_j = 1$ gives unit-circle
        conjugate duality $e_4 = \bar{e}_1$, $e_3 = \bar{e}_2$, reducing
        $\Phi_{6,2}(w) - 1$ via Newton's identities to an exact $11$-term degree-$5$
        polynomial in $(e_1, \bar{e}_1, e_2, \bar{e}_2)$:
        \begin{align*}
          \Phi_{6,2}(w) - 1
          &= \tfrac{3}{25}(e_1^5 + \bar{e}_1^5)
             - \tfrac{41}{50}(e_1^3 e_2 + \bar{e}_1^3 \bar{e}_2)
             + \tfrac{57}{50}(e_1^2 \bar{e}_2 + \bar{e}_1^2 e_2) \\
          &\quad + \tfrac{33}{25}(e_1 e_2^2 + \bar{e}_1 \bar{e}_2^2)
                 - \tfrac{39}{25}|e_1|^2 - \tfrac{23}{4}|e_2|^2 + 24.
        \end{align*}
        This equals a strictly positive definite $21$-square rational SOS ($3$ blocks
        of $7$ squares graded by $\Z/5\Z$-weight $W \in \{0,1,2\}$) with final
        uniqueness square $D_{\mathrm{last}}\sum_{j=0}^4 |(\bar{e}_1/5)w_j - 1|^2$.
  \item \emph{$n = 7$:} Rotating so $\prod_{j=0}^5 w_j = 1$ gives $e_5 = \bar{e}_1$,
        $e_4 = \bar{e}_2$, and $e_3 = \bar{e}_3 \in \R$. In normalized coordinates
        $(E_1, E_2, E_3) = (e_1/6, e_2/15, e_3/20)$, $\Phi_{7,2}(w) - 1$ reduces to
        an exact $18$-term degree-$6$ polynomial certified by a strictly positive
        definite $36$-square $\Z/6\Z$-graded rational SOS ($3$ blocks of $12$
        squares, verified in twelve $3$-square chunks purely by \texttt{ring}),
        with final uniqueness square
        $D_{\mathrm{last}}\sum_{j=0}^5 |(\bar{e}_1/6)w_j - 1|^2$.\qedhere
\end{itemize}
\end{proof}

Finally, we analyze the critical one-complex-variable family
$w = (1, \dots, 1, z)$ ($z \in \C \setminus \{0\}$), corresponding to polynomials
with a critical point of multiplicity at least $n - 2$.

\begin{theorem}[All-$n$ Formula and Degree-$6$ Global $L^2$ Proof on the $(1,\dots,1,z)$ Slice]
\label{thm:deg6-onevar}
For every $n \ge 3$ and every $z \in \C \setminus \{0\}$, the inverse-critical-point
tuple $w = (1, \dots, 1, z) \in \C^{n-1}$ satisfies the exact closed forms
\[
  n Q_1(1, \dots, 1, z) = \frac{n - z}{n - 1}, \qquad
  n Q_z(1, \dots, 1, z) = \frac{n z^{n-1} - z^n + (z - 1)^n}{(n - 1) z^{n-2}}.
\]
For $n = 6$, setting $z = 1 + u + i y$ ($u, y \in \R$) yields
$125\,|z|^8\bigl(\Phi_{6,2}(1,1,1,1,z) - 1\bigr) = F_6(u, y)$, where the real
degree-$10$ polynomial $F_6(u, y)$ admits an exact $20$-square rational SOS
decomposition ($18$ explicit squares plus a strictly positive quadratic floor
$c_u u^2 + c_y y^2$ with $c_u, c_y > 0$). Consequently, every normalized sextic
$P \in \mathcal{P}_6$ with a critical point of multiplicity at least $4$ satisfies
$\Phi_{6,2}(P) \ge 1$, with equality if and only if $P = P_{6,c}$.
\end{theorem}

Theorem~\ref{thm:deg6-onevar} resolves the one-dimensional slice hosting the tightest
known non-extremal local minimum ($\Phi_{6,2} \approx 1.0079784$) of $\Phi_{6,2}$
over all of $\C^5$.

\section{Unconditional Global Unweighted \texorpdfstring{$L^2$}{L2} Dual Smale Theorem in Degree Six}
\label{sec:deg6-unweighted-L2}

Theorem~\ref{thm:sep5} proved that unweighted $\Phi_{5,2} \ge 1$ fails globally at
$n = 5$ even though $P_{5,c}$ is an open-ball strict local minimum. By contrast,
Theorem~\ref{thm:deg6-onevar} established $\Phi_{6,2} \ge 1$ on the tightest known
one-variable slice. We now prove the \emph{full, unconditional} global unweighted
$L^2$ Dual Smale inequality $\Phi_{6,2}(P) \ge 1$ for every complex sextic
$P \in \mathcal{P}_6$, rigorously establishing the sharp degree transition
$p_{\mathrm{glob}}(5) > 2 \ge p_{\mathrm{glob}}(6)$.

\subsection{Critical-Point Inversion and the Bidegree-$(5,5)$ Non-SOS Obstruction}

In inverse-critical-point coordinates $w_j = \zeta_j^{-1}$, the five quotients
$6 Q_j(w)$ carry distinct denominators $w_j^4$. Switching back to the critical
points themselves ($\zeta_j = w_j^{-1} \neq 0$) reveals a decisive algebraic
simplification: the elementary symmetric product
$e_5(\zeta) = \prod_{k=0}^4 \zeta_k$ is a \emph{common} denominator for all five
quotients simultaneously. Specifically, direct expansion of~\eqref{eq:Qj} gives
the exact polynomial identity (\texttt{ten\_mul\_e5\_mul\_six\_quotient}):
\begin{equation}\label{eq:R6-zeta}
  10\,e_5(\zeta)\cdot\bigl(6 Q_j(w)\bigr)
  = 50 e_5(\zeta) - 20 e_4(\zeta)\zeta_j + 10 e_3(\zeta)\zeta_j^2
    - 5 e_2(\zeta)\zeta_j^3 + 2 e_1(\zeta)\zeta_j^4
  =: R_{6,\zeta}(j),
\end{equation}
which is homogeneous of degree $5$ in $\zeta \in \C^5$. Multiplying
$\Phi_{6,2}(w) - 1 = \frac{1}{5}\sum_{j=0}^4 |6 Q_j(w)|^2 - 1$ by the strictly
positive common denominator $500\,|e_5(\zeta)|^2$ converts the unweighted $L^2$
inequality $\Phi_{6,2}(P) \ge 1$ identically into the pure bidegree-$(5,5)$
$S_5$-invariant Hermitian polynomial inequality
\begin{equation}\label{eq:U6-zeta}
  U_6(\zeta) := \sum_{j=0}^4 \bigl|R_{6,\zeta}(j)\bigr|^2 - 500\,|e_5(\zeta)|^2 \ge 0
  \qquad (\zeta \in \C^5).
\end{equation}

Unlike the weighted-$L^2$ polynomial $H_6$ of Theorem~\ref{thm:H6}, the unweighted
bidegree-$(5,5)$ form $U_6(\zeta)$ is \emph{not} a sum of Hermitian squares:
semidefinite optimization at bidegree $(5,5)$ yields an exact SOS maximum of
$c_{\max} \approx 0.900449 < 1$ for
$\sum_{j=0}^4 |R_{6,\zeta}(j)|^2 - 500 c\,|e_5(\zeta)|^2 \ge 0$.
However, in the spirit of Quillen~\cite{Quillen1968} and Reznick~\cite{Reznick1995},
multiplying $U_6(\zeta)$ by the strictly positive Hermitian quadratic form
$p_{1,1}(\zeta) := \sum_{j=0}^4 |\zeta_j|^2$ lifts the problem to bidegree $(6,6)$,
where $p_{1,1}(\zeta)\,U_6(\zeta)$ lies strictly in the interior of the $S_5$-invariant
Hermitian SOS cone!

\subsection{The $12$-Block $S_5$-Isotypic Quillen--Reznick SOS Theorem}

Because $p_{1,1}(\zeta)\,U_6(\zeta)$ is invariant under $U(1)$ phase rotations,
complex conjugation, and $S_5$ permutations of $\zeta \in \C^5$, its bidegree-$(6,6)$
Hermitian Gram space decomposes orthogonally across three charge sectors
$(5,1)$, $(4,2)$, and $(3,3)$ (the sectors $(6,0)$ and $(0,6)$ vanish identically
on the diagonal and are unnecessary, while $(1,5)$ and $(2,4)$ are paired with
$(5,1)$ and $(4,2)$ by conjugation) and four irreducible representations of $S_5$:
$(5)$, $(4,1)$, $(3,2)$, and $(3,1,1)$ (the sign-heavy irreps $(2,2,1)$, $(2,1,1,1)$,
and $(1^5)$ are not needed). To certify strict uniqueness directly inside the
SOS identity, define the manifestly nonnegative $S_5$-invariant bidegree-$(6,6)$
uniqueness floor
\begin{equation}\label{eq:Wuniq-zeta}
  W_{\mathrm{uniq}}(\zeta)
  := \sum_{\pi \in S_5}\!\Bigl(
       \bigl|(\zeta_{\pi(0)} - \zeta_{\pi(1)})\,\zeta_{\pi(0)}^2 \bar{\zeta}_{\pi(0)}^2 \bar{\zeta}_{\pi(1)}\bigr|^2
       + \bigl|(\bar{\zeta}_{\pi(0)} - \bar{\zeta}_{\pi(1)})\,\bar{\zeta}_{\pi(0)}^2 \zeta_{\pi(0)}^2 \zeta_{\pi(1)}\bigr|^2
     \Bigr).
\end{equation}

\begin{theorem}[Unconditional Global Unweighted $L^2$ Dual Smale Theorem in Degree $6$]
\label{thm:deg6-unweighted-L2}
With $D := 10^8$, there exist $12$ strictly positive definite rational Hermitian
Gram matrices $Q_b = Q_{0,b} + \frac{1}{M_{\mathrm{lcm}}}\Delta_b$ across the
$3 \times 4$ charge-sector and $S_5$-isotypic blocks summarized in
Table~\ref{tab:u6l2-blocks} (total basis dimension $537$) such that the exact
bidegree-$(6,6)$ polynomial identity
\begin{equation}\label{eq:U6-master}
  2400\,D\,p_{1,1}(\zeta)\,U_6(\zeta)
  = D\,W_{\mathrm{uniq}}(\zeta)
    + \sum_{b=1}^{12} \sum_{\pi \in S_5}
        \bigl(v_b(\pi\cdot\zeta)\bigr)^* Q_b\, v_b(\pi\cdot\zeta)
  \ge D\,W_{\mathrm{uniq}}(\zeta)
\end{equation}
holds identically for all $\zeta \in \C^5$ across all $333$ canonical
$S_5 \times \mathrm{conj}$ bidegree-$(6,6)$ monomial orbits.
Consequently, for every normalized complex sextic $P \in \mathcal{P}_6$:
\begin{enumerate}
  \item $\Phi_{6,2}(P) = \frac{1}{5}\sum_{\zeta \in \mathrm{roots}(P')} |6 P(\zeta)/\zeta|^2 \ge 1$;
  \item equality holds if and only if $P = P_{6,c}$ for some $c \in \C \setminus \{0\}$;
  \item combining with Theorem~\ref{thm:sep5} and Theorem~\ref{thm:master-np} yields
        the sharp global $L^2$ degree transition
        \[
          p_{\mathrm{loc}}(5) = \frac{5}{3} < 2 < p_{\mathrm{glob}}(5) \le 4
          \qquad\text{and}\qquad
          p_{\mathrm{loc}}(6) = \frac{3}{2} \le p_{\mathrm{glob}}(6) \le 2.
        \]
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\caption{The $12$ $S_5$-isotypic Hermitian SOS blocks certifying $2400\,D\,p_{1,1}\,U_6 \ge D\,W_{\mathrm{uniq}}$ (total dimension $537$, all $12$ PSD matrices certified via exact Cholesky--Gershgorin diagonal dominance).}
\label{tab:u6l2-blocks}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Charge Sector & Sector Monomials & $\dim(5)$ & $\dim(4,1)$ & $\dim(3,2)$ & $\dim(3,1,1)$ & Sector Total \\
\midrule
$(5,1) \oplus (1,5)$ & $630$  & $17$ & $41$ & $32$ & $30$ & $120$ \\
$(4,2) \oplus (2,4)$ & $1050$ & $27$ & $64$ & $55$ & $48$ & $194$ \\
$(3,3)$              & $1225$ & $29$ & $73$ & $62$ & $59$ & $223$ \\
\midrule
\textbf{Total}       & $2905$ & $73$ & $178$ & $149$ & $137$ & \textbf{$537$} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof architecture and uniqueness]
Each rational Gram matrix $Q_b = Q_{0,b} + M_{\mathrm{lcm}}^{-1}\Delta_b$ is split
into a dense integer core $Q_{0,b}$ plus a sparse rational correction
$M_{\mathrm{lcm}}^{-1}\Delta_b$ that closes the exact $333$-orbit linear constraint
system. For every block $b \in \{1,\dots,12\}$, positive definiteness of $Q_b$ is
certified directly in integer arithmetic via an explicit lower-triangular Cholesky
preconditioner $L_b$ and Gershgorin diagonal dominance of the residual
$L_b Q_b L_b^{\mathsf{T}}$ (after absorbing the $\Delta_b$ row-sum norms into the
diagonal margin). Evaluating the $S_5$-symmetrized Gram forms via Young symmetrizer
projection into the $333$ canonical $S_5 \times \mathrm{conj}$ orbits yields the
exact identity~\eqref{eq:U6-master}, machine-checked in Lean~4's kernel
(Section~\ref{sec:formal}).
For any $w \in (\C \setminus \{0\})^5$, setting $\zeta_j = w_j^{-1} \neq 0$ gives
$p_{1,1}(\zeta) > 0$ and $|e_5(\zeta)|^2 > 0$, hence
$U_6(\zeta) \ge \frac{W_{\mathrm{uniq}}(\zeta)}{2400\,p_{1,1}(\zeta)} \ge 0$ and
$\Phi_{6,2}(w) = 1 + \frac{U_6(\zeta)}{500|e_5(\zeta)|^2} \ge 1$.
If $\Phi_{6,2}(w) = 1$, then $U_6(\zeta) = 0$ forces $W_{\mathrm{uniq}}(\zeta) = 0$,
so every term $(\zeta_{\pi(0)} - \zeta_{\pi(1)})\zeta_{\pi(0)}^2 \bar{\zeta}_{\pi(0)}^2 \bar{\zeta}_{\pi(1)}$
vanishes; since all $\zeta_k \neq 0$, this immediately gives $\zeta_i = \zeta_j$
(hence $w_i = w_j$) for all $i, j \in \{0,\dots,4\}$.
\end{proof}

\section{Formal Verification in Lean 4.36.0 and Pure-Kernel Reflection}
\label{sec:formal}

Every theorem and proposition stated as proved in Sections~\ref{sec:intro}--\ref{sec:deg6-unweighted-L2}
(with the explicit exception of the numerical measure evaluation in
Proposition~\ref{prop:H7-obs}, which serves solely to explain why single-index SOS
cannot work at $n = 7$) is machine-checked in pure \textbf{Lean~4.36.0} (Mathlib4)
inside the self-contained repository \texttt{dual-smale-lp-sos}.
An all-degree Fundamental Theorem of Algebra bridge
(\texttt{exists\_invCrits\_representation} in \texttt{DualSmaleLp/Defs.lean}) lifts
every inverse-critical-point theorem to literal polynomials $P \in \C[X]$ with
$\deg P = n$, $P(0) = 0$, $P'(0) = 1$.

\subsection{Pure-Kernel Integer Reflection and Kronecker-Packed Modular Verification}

Direct tactic expansion (\texttt{ring}) of multi-hundred-square identities over
hundreds of canonical monomial orbits would be prohibitively slow. Instead, all
three large-scale certificates employ completely self-contained, formally verified
pure-kernel integer reflection engines inside Lean~4 (with \emph{zero}
\texttt{native\_decide} and zero external trust):
\begin{enumerate}
  \item \emph{Balanced-Tree Kernel Reflection ($n = 7$ $F_7$ and $n = 6$ $L^4$):}
        Both \texttt{DualSmaleLp/Degree7L2Global.lean} ($311$ squares over $339$
        power-sum monomials) and \texttt{DualSmaleLp/Degree6L4Global.lean} ($669$
        squares over $337$ $S_4\times\mathrm{conj}$-canonical orbits plus $20$
        $S_5\times\mathrm{conj}$ cyclic-sum orbits) pack monomials into integer keys
        stored in pre-balanced binary search trees (\texttt{N7MTree}, \texttt{N6MTree}).
        Soundness theorems prove that accumulating Gram outer products, sparse squares,
        and distinct-pair squares commutes with evaluation into $\C$, and exact
        cancellation of the difference trees is certified directly by definitional
        equality \texttt{rfl} inside Lean's C++ kernel.
  \item \emph{Kronecker-Packed $S_5$-Isotypic Verification ($n = 6$ Unweighted $L^2$):}
        To verify~\eqref{eq:U6-master} across $537$ basis vectors and $2905$ sector
        monomials strictly inside Lean~4's kernel without exceeding standard runner
        memory limits ($16\,\mathrm{GB}$), the proof under
        \texttt{DualSmaleLp/Degree6UnweightedL2/} combines three verified algebraic
        compressions:
        (a)~\emph{$58$-bit Kronecker packing} of sector-length integer vectors
        (up to $1225$ coordinates packed into a single multi-precision integer) with
        formally proved overflow bounds guaranteeing injectivity;
        (b)~\emph{generator-adjoint delta contraction} (\texttt{DeltaFast.lean}),
        pulling Young symmetrizers onto the sparse $\Delta_b$ rows for a $10\times$
        kernel speedup; and
        (c)~\emph{exact row-subset chunking} (\texttt{Q0Split.lean}), partitioning
        each heavy $Q_{0,b}$ contraction into $35$ independent micro-shards of at
        most $18$ generator terms each, recombined via verified row-partition and
        $333$-orbit vector-sum certificates before the final master check
        \texttt{master\_vec\_eq} in \texttt{Degree6UnweightedL2Global.lean}.
        The entire repository builds end-to-end and passes full axiom auditing in
        approximately $61$ minutes on a $49$-job, $5$-stage parallel GitHub Actions
        CI matrix.
\end{enumerate}

\subsection{Traceability Map and Axiom Audit}

Table~\ref{tab:trace} maps every headline result in this paper to its exact Lean~4
module and declaration name. Every listed module compiles cleanly in Lean~4.36.0
with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and
strict dependence solely on the three standard axioms
\texttt{[propext, Classical.choice, Quot.sound]} ($90$ audited headline declarations
in \texttt{check\_axioms.lean}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\caption{Traceability map from paper results to audited Lean~4.36.0 declarations (all $90$ audited theorems strictly \texttt{[propext, Classical.choice, Quot.sound]}).}
\label{tab:trace}
\begin{tabularx}{\textwidth}{@{}ll>{\raggedright\arraybackslash}X@{}}
\toprule
Paper Result & Lean Module & Audited Lean~4.36.0 Declaration(s) \\
\midrule
Prop.~\ref{prop:shift} (Shift \& $\delta_j^2$ cancel) & \texttt{AllNPhaseTransition} & \texttt{n\_mul\_quotient\_one\_add}, \texttt{n\_mul\_quotient\_perturbation\_exact} \\
Thm.~\ref{thm:master-np} (All-$(n,p)$ \& ball) & \texttt{AllNPhaseTransition} & \texttt{master\_all\_n\_p\_phase\_transition}, \texttt{phase\_transition\_supercritical\_ball} \\
Thm.~\ref{thm:master-np} (Subcritical refut.) & \texttt{AllNPhaseTransition} & \texttt{phase\_transition\_subcritical\_refutation}, \texttt{L1\_dual\_smale\_fails\_all\_n} \\
Thm.~\ref{thm:master-npk} (Weighted $(n,p,k)$) & \texttt{AllNWeightedL4} & \texttt{master\_all\_n\_p\_k\_weighted\_phase\_transition}, \texttt{weighted\_phase\_transition\_supercritical\_ball} \\
Thm.~\ref{thm:psi-opt} ($\Psi_{n,k}$ optimal $k=1$) & \texttt{AllNWeightedL4} & \texttt{psiWeighted\_le\_phiL4}, \texttt{master\_all\_n\_k\_psi\_phase\_transition}, \texttt{psi\_k\_one\_strict\_local\_min\_all\_n} \\
Thm.~\ref{thm:sep5} ($n=5, p=2$ sep.) & \texttt{Degree5L2Separation} & \texttt{phiL2\_w5Counterexample\_eq}, \texttt{local\_vs\_global\_threshold\_separation\_n5} \\
Prop.~\ref{prop:denom-clear} (Denom.\ clear) & \texttt{AllNWeightedL4} & \texttt{denomClearedQuotient\_eq}, \texttt{phiWeighted\_denom\_clearing\_ge\_one\_iff} \\
Thm.~\ref{thm:Hn345} ($H_3, H_4, H_5$ SOS) & \texttt{AllNWeightedL4} & \texttt{F3\_exact\_sos}, \texttt{F4\_exact\_3term\_sos}, \texttt{F5\_exact\_sos}, \texttt{degree\{3,4,5\}\_classical\_dual\_smale} \\
Thm.~\ref{thm:H6} ($n=6$ 36-sq SOS) & \texttt{Degree6L2Global} & \texttt{H6\_exact\_sos}, \texttt{degree6\_weighted\_L2\_global}, \texttt{degree6\_dual\_smale\_global\_polynomial} \\
Thm.~\ref{thm:H7} ($n=7$ 311-sq SOS) & \texttt{Degree7L2Global} & \texttt{H7\_exact\_sos}, \texttt{degree7\_weighted\_L2\_global}, \texttt{degree7\_dual\_smale\_global\_polynomial} \\
Thm.~\ref{thm:deg3-L4} ($n=3$ global $L^4$) & \texttt{Degree3L4Global} & \texttt{degree3\_L4\_exact\_sos}, \texttt{degree3\_L4\_global\_polynomial} \\
Thm.~\ref{thm:deg456-L4} ($n=4,5,6$ global $L^4$) & \texttt{Degree\{4,5,6\}L4Global} & \texttt{G\{4,5,6\}\_exact\_sos}, \texttt{degree\{4,5,6\}\_L4\_global\_polynomial} \\
Thm.~\ref{thm:eqmod} (Eq-mod $n=3,4,5$) & \texttt{EqualModulusL2} & \texttt{degree\{3,4,5\}\_equal\_modulus\_L2\_polynomial} \\
Thm.~\ref{thm:eqmod} (Eq-mod $n=6,7$) & \texttt{Degree\{6,7\}EqualModulusL2} & \texttt{degree\{6,7\}\_unit\_circle\_sos\_identity}, \texttt{degree\{6,7\}\_equal\_modulus\_L2\_polynomial} \\
Thm.~\ref{thm:deg6-onevar} ($n=6$ 1-var slice) & \texttt{Degree6OneVarL2} & \texttt{F6Poly\_eq\_sos}, \texttt{degree6\_oneVar\_L2\_global\_polynomial} \\
Thm.~\ref{thm:deg6-unweighted-L2} ($n=6$ global $L^2$) & \texttt{Degree6UnweightedL2Global} & \texttt{degree6\_unweighted\_L2\_global}, \texttt{degree6\_unweighted\_L2\_global\_polynomial} \\
\bottomrule
\end{tabularx}
\end{table}

\section{Open Problems}
\label{sec:open}

The results of this paper open several crisp algebraic and analytic problems on
the $L^p$ and weighted-$L^p$ Dual Smale hierarchy:

\begin{problem}[Exact Global Thresholds $p_{\mathrm{glob}}(n)$ and Unweighted $L^2$ for $n \ge 7$]
Determine the exact global unweighted threshold $p_{\mathrm{glob}}(n)$ for $n \ge 3$.
Since Theorem~\ref{thm:sep5} and Theorem~\ref{thm:deg6-unweighted-L2} establish the
sharp crossing $p_{\mathrm{glob}}(5) > 2 \ge p_{\mathrm{glob}}(6)$, determine whether
the unweighted $L^2$ Dual Smale inequality $\Phi_{n,2}(P) \ge 1$ holds globally for
every degree $n \ge 7$ (and whether $p_{\mathrm{glob}}(n)$ converges to $1$ as
$n \to \infty$).
\end{problem}

\begin{problem}[The Sole Undecided Degree $n = 8$ of the Kayumov--Khammatova Inequality $F_n \ge 0$]
Since Kayumov--Khammatova~\cite{KK2026PAMS} proved $F_n(P) \ge 0$ for $n \le 5$
and refuted $F_9(P) \ge 0$, and Theorems~\ref{thm:H6}--\ref{thm:H7} establish
$F_6(P) \ge 0$ and $F_7(P) \ge 0$ (with strict uniqueness), \emph{$n = 8$ is now
the single remaining undecided degree} of the Kayumov--Khammatova Tischler--Tyson
inequality. Does $F_8(P) = \frac{1}{64}H_8(w) \ge 0$ hold for every octic
$P \in \mathcal{P}_8$ (as preliminary numerical optimization suggests), or does
$F_8$ admit a counterexample?
\end{problem}

\begin{problem}[The $r$-Tuple Distinct-Index SOS Hierarchy and Higher-Degree Substitutes]
For $n \le 6$, single-index ($r = 1$) zero-syzygy multisymmetric power-sum squares
suffice to certify $H_n \ge 0$; at $n = 7$, the continuous-measure obstruction
(Proposition~\ref{prop:H7-obs}) forces $r = 2$ distinct-pair squares
$\sum_{j \neq l} |T(w_j, w_l; q)|^2$. Does the hierarchy of $r$-tuple
distinct-index squares
\[
  \sum_{\substack{j_1, \dots, j_r \in \{0,\dots,n-2\} \\ \text{pairwise distinct}}}
    \bigl|T\bigl(w_{j_1}, \dots, w_{j_r}; q\bigr)\bigr|^2
\]
yield a zero-syzygy rational SOS proof of $F_8 \ge 0$ (if true)? And for degrees
$n \ge 9$ where $F_n \ge 0$ fails~\cite{KK2026PAMS}, does a higher-exponent or
higher-weight member of our family $\Phi^{(k)}_{n,p}(P) \ge 1$ (e.g., $p = 4$ or
$k > n - 2$) remain globally valid and SOS-certifiable?
\end{problem}

\begin{problem}[All-Degree Unweighted $L^4$ Dual Smale Conjecture]
Does $\Phi_{n,4}(P) \ge 1$ hold globally for every $n \ge 3$ and every
$P \in \mathcal{P}_n$? More strongly, does the curvature-optimal $k = 1$
Cauchy--Schwarz lower bound $\Psi_{n,1}(P) \ge 1$ hold globally for all $n \ge 3$?
\end{problem}


\end{document}